\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Generic irreducibility of Laplace eigenspaces},
  pdfauthor={Yexu Xing},pdflang={en}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\G}{\mathcal G}
\newcommand{\dd}{\mathrm d}
\newcommand{\av}{\operatorname{Av}}
\DeclareMathOperator{\tf}{tf}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\vol}{vol}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doilink}[2]{\href{https://doi.org/#1}{#2}}

\title{Generic irreducibility of Laplace eigenspaces}
\author{Yexu Xing}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let a compact connected Lie group act smoothly on a closed connected manifold of dimension at least two. We study the irreducibility of real Laplace eigenspaces for generic invariant metrics. For nontransitive actions with positive-dimensional principal orbits, we prove generic irreducibility whenever the principal stabilizer is trivial. In positive orbit codimension, when the principal orbit has dimension at least two and irreducible isotropy, generic irreducibility is equivalent to transitivity of the stabilizer on the unit tangent sphere of the orbit. When this transitivity fails, every invariant metric has eigenspaces with arbitrarily many irreducible summands.

We give a complete criterion for actions of tori, compact connected groups of rank one and finite central quotients of $\mathrm{SU}(2)\times A$ with $A$ a torus. This includes transitive actions. When the principal stabilizer projects to a cyclic rotation group of order at least three in $\mathrm{SO}(3)$, the criterion is whether a change of frame reverses its axis. In each exceptional case we identify the least spin at which two irreducible summands must occur in a common eigenspace.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}
For a $G$-invariant Riemannian metric, the Laplacian commutes with the action of $G$ on functions. Each real eigenspace is therefore a $G$-module, which may be irreducible even when the eigenvalue has multiplicity greater than one. Yau's Problem~42 \cite{Y}, in the formulation recalled in \cite[Section~1]{MS}, concerns the irreducibility of all these modules for a generic $G$-invariant metric. The principal bundle case also appears in \cite[p.~409, remark~(2)]{Z}.

Generic irreducibility can depend on how the principal orbits are joined. Let $C_m$ be the subgroup of rotations about an axis in $\mathrm{SO}(3)$ generated by the rotation through $2\pi/m$, with $m\ge3$. On the product of a two-torus and $\mathrm{SO}(3)/C_m$, with rotations acting on the second factor, two copies of the same representation occur together in one eigenspace for every invariant metric. Gluing the same fibres by a half-turn that reverses the axis gives a bundle on which every eigenspace is irreducible for a generic invariant metric. Section~\ref{sec:spin} gives the construction.

Throughout, $G$ is a compact connected Lie group with a smooth left action on a closed connected manifold $M$ of dimension $n\ge2$. Let $\G$ be the space of smooth Riemannian metrics $g$ with $z^*g=g$ for every $z\in G$, in the $C^\infty$ topology. It is nonempty by averaging and is a Baire space, being an open cone in the Fr\'echet space of invariant smooth symmetric two-tensors. A property is generic if it holds on a residual set, one containing a countable intersection of open dense sets.

We use the nonnegative scalar Laplacian $\Delta_g=-\operatorname{div}_g\nabla_g$ and put
\[
 E_\lambda(g)=\{u\in C^\infty(M,\R):\Delta_g u=\lambda u\},\qquad
 (z\cdot u)(x)=u(z^{-1}x).
\]
For a finite-dimensional real $G$-module $V$, let $\ell_G(V)$ count its irreducible summands with multiplicity in an orthogonal decomposition for an invariant inner product. Thus $\ell_G(\bigoplus_\alpha L_\alpha^{\oplus m_\alpha})=\sum_\alpha m_\alpha$ for pairwise inequivalent irreducible real modules $L_\alpha$. This number is independent of the decomposition by complete reducibility and uniqueness of multiplicities. We call $g$ \emph{$G$-simple} when $\ell_G(E_\lambda(g))=1$ for each eigenvalue $\lambda$. The zero eigenspace consists of constants. On another space $X$ with metric $h$ we write $E_\mu(X,h)$, or $E_\mu(X)$ when the metric is understood.

Write $G_x=\{z\in G:zx=x\}$ for the stabilizer of $x$. By the principal orbit theorem, some closed subgroup $H$ has
\[
 M_0=\{x\in M:G_x\text{ is conjugate to }H\}
\]
open and dense. The principal orbit is $F=G/H$, with base point $o=eH$ for the identity $e$ of $G$. Put $d_F=\dim F$ and $q=n-d_F$. A principal chart identifies an invariant open subset of $M$ equivariantly with $B^q\times F$ with $B^q$ an open ball on which $G$ acts trivially. Such charts exist about principal orbits by the slice theorem. Indeed the stabilizer acts trivially on the normal slice there. We use these results also for closed subgroups, whose actions are proper by compactness \cite[Theorems 3.57 and 3.82]{AB}.

\paragraph{Comparison with one orbit.}
The first result uses a single principal chart. The orbit metric in the comparison can be chosen independently of the ambient metric.

\begin{main}\label{thm:A}
Suppose $d_F>0$ and $q>0$. There is a residual set of $g\in\G$ with the following property. For each invariant metric $h$ on $F$ there is a constant $C_{g,h}>0$ such that for every eigenvalue $\lambda$ on $M$ there is a real $G$-equivariant linear injection
\begin{equation}\label{eq:upper}
 E_\lambda(g)\ \lhook\joinrel\longrightarrow\ E_\mu(F,h)
 \qquad\text{for some }\mu\le C_{g,h}\lambda .
\end{equation}
On this same set, $g$ is $G$-simple if \textup{(i)} $H=\{e\}$ or \textup{(ii)} $F$ admits a $G$-simple invariant metric.
\end{main}

The injection bounds the number of summands by $\ell_G(E_\mu(F,h))$. The residual set is independent of $h$. In (i) the action need only be free on $M_0$. We do not require a single $G$-simple left-invariant metric on $G$. This covers principal bundles with positive-dimensional compact connected structure group over a positive-dimensional base. We allow the volumes of the orbits to vary.

In Section~\ref{sec:pers} we follow an eigenspace under analytic variation. In orbit codimension one we test all powers of several orbit Laplacians on the same initial data. In higher codimension we use an annulus whose cross-section has orbit codimension $q-1$. Two scales on either side of a short transition force incompatible identities for a normal derivative. A comparison of infinitesimal actions then bounds $\mu$.

\paragraph{Irreducible isotropy.}
The isotropy representation on $F$ is $h\mapsto \dd(h\cdot)_o$ on $T_oF$ for $h\in H$. Its real irreducibility makes the invariant metric unique up to scale. For such a metric $h$ we write $S(T_oF)=\{v\in T_oF:h_o(v,v)=1\}$. Transitivity of $H$ on this sphere is independent of scale.

\begin{main}\label{thm:B}
Suppose $d_F\ge2$, $q>0$ and the isotropy representation on $T_oF$ is irreducible over $\R$. The following are equivalent.
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item[\textup{(a)}] Some $g\in\G$ is $G$-simple.
\item[\textup{(b)}] The $G$-simple metrics are residual in $\G$.
\item[\textup{(c)}] The invariant metric on $F$, up to scale, is $G$-simple.
\item[\textup{(d)}] $H$ acts transitively on $S(T_oF)$.
\end{enumerate}
If these conditions fail, then for every $g\in\G$ the numbers $\ell_G(E_\lambda(g))$ are unbounded as $\lambda$ varies.
\end{main}

For a compact connected semisimple $G$ and a closed subgroup $K$, the \emph{standard metric} on $X=G/K$ is induced by the negative Killing form $-B_G(U,V)=-\tr(\operatorname{ad}_U\operatorname{ad}_V)$, with $\operatorname{ad}_U(V)=[U,V]$ for $U,V\in\mathfrak g=\operatorname{Lie}(G)$. The tangent space at $eK$ identifies with the orthogonal complement of the Lie algebra of $K$.

\begin{main}\label{thm:C}
Let $G$ be compact, connected and semisimple and $K$ a closed subgroup. Suppose $X=G/K$ has dimension at least two. Its standard metric is $G$-simple if and only if $K$ acts transitively on the unit sphere in $T_{eK}X$. Otherwise $\ell_G(E_\mu(X))$ is unbounded.
\end{main}

Section~\ref{sec:cas} proves Theorem~\ref{thm:C}. If transitivity fails and two independent highest weights occur, rotations and dilations produce arbitrarily many occurring weights at one eigenvalue. If the weights lie on a line, a lower bound on the number of $K$-invariant eigenfunctions forces large multiplicities. We then prove Theorem~\ref{thm:B} by transferring whole eigenspaces from a finite quotient of $F$ to $M$.

For $\mathrm{SO}(m)$ rotating the first factor of the unit sphere in $\R^m\oplus\R$, $m\ge3$, the principal orbit is $S^{m-1}$ with stabilizer $\mathrm{SO}(m-1)$ transitive on its unit tangent sphere. Both poles are fixed. If $m=2$ the stabilizer is trivial and cannot permute the two unit tangent vectors transitively, but Theorem~\ref{thm:A}(i) still applies. This explains the dimension condition in Theorem~\ref{thm:B}.

\paragraph{Rank one.}
We determine when generic simplicity holds for actions of the circle, $\mathrm{SO}(3)$ and $\mathrm{SU}(2)$, the compact connected groups of rank one (maximal torus dimension one). Here spin $j$ denotes the representation with complex highest weight $2j$ in the $\mathrm{SU}(2)$ convention, so $j$ is a nonnegative integer or half-integer. Only integers descend to $\mathrm{SO}(3)$. For the two nonabelian groups let $\pi:G\to\mathrm{SO}(3)$ be respectively the identity and the double covering. Put $H'=\pi(H)$. Write $C_m$ for the rotation group of order $m$ about an axis, and $\mathsf T,\mathsf O,\mathsf I$ for the rotation groups of a regular tetrahedron, octahedron and icosahedron. Subgroups are understood up to conjugacy.

For a closed subgroup $H$ put $N_G(H)=\{z\in G:zHz^{-1}=H\}$ and $W=N_G(H)/H$. A frame is a point $x$ on a principal orbit with $G_x=H$. Thus the frame space is $(M_0)^H$. Indeed, $H\subset G_x$ for $x\in M_0$ forces equality since the two groups are conjugate and have the same dimension and number of components. A frame identifies $G/H$ with the orbit by $zH\mapsto zx$. The group $W$ acts on frames by $w\cdot x=wx$, using a representative in $N_G(H)$. We use the following frame elements in $W$ for $d_F>0$.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item For $q\ge2$, choose a connected component $P_0$ of the frame space $(M_0)^H$. Take the group $\Gamma$ generated by $\{w\in W:wP_0=P_0\}$ and the reflections at nonprincipal orbit-type strata of codimension one. In a normal slice at such a stratum the kernel of the slice action can be chosen to be $H$. The nonidentity element of the quotient of the stabilizer by $H$ then gives the reflection in $W$, with the frame on one side chosen in $P_0$.
\item For $q=1$, the orbit space is a circle or a closed interval. On a cut circle take a continuous frame and record the element carrying its initial value to its final value. On an interval choose a frame on the interior that is radial in slices near its ends. Record the reflection at each endpoint whose orbit is a hypersurface and the identity at an end of higher codimension.
\item For $q=0$, take the identity.
\end{itemize}
For the two nonabelian groups project these elements to $N_{\mathrm{SO}(3)}(H')/H'$ by $\pi$. For $H'=C_m$ with $m\ge3$, a reversal means that some datum sends a unit vector along the axis to its negative. For $H'=\mathsf T$ the data are in $\mathsf O/\mathsf T$ and are called trivial if all equal the identity.

Let $h_0$ be the normal homogeneous metric on $F$ induced by an $\operatorname{Ad}(G)$-invariant inner product on $\mathfrak g$. We call the real eigenspaces $V(\mu)=E_\mu(F,h_0)$ \emph{shells}. For an orthonormal basis $(X_i)$ of $\mathfrak g$ the corresponding Casimir on $M$ is
\[
 \mathcal C=-\sum_i \mathcal X_i^2,\qquad
 (\mathcal X_i f)(x)=\left.\frac{\dd}{\dd t}\right|_{t=0}f(\exp(-tX_i)x).
\]
For the rank-one tables we use $-B_G/2$ on $\mathrm{SO}(3)$ and its pullback to $\mathrm{SU}(2)$. Indeed, for $X_uv=u\times v$ we have $B_G(X_u,X_v)=-2u\cdot v$. Thus spin $j$ has eigenvalue $j(j+1)$ in this convention and $j(j+1)/2$ for the standard metric of Section~\ref{sec:cas}.

A shell \emph{fails} if for every $g\in\G$ some $E_\lambda(g)$ contains a reducible nonzero $G$-submodule on which this Casimir acts by $\mu$. We then call the corresponding spin a failing spin. Propositions~\ref{thm:D}, \ref{thm:E} and~\ref{thm:G} give the precise tests used below.

\begin{main}\label{thm:I}
For a compact connected group of rank one the $G$-simple metrics are generic except in the cases in the table, where no such metric exists. All exceptions have $G=\mathrm{SO}(3)$ or $\mathrm{SU}(2)$ and $d_F>0$. The last column gives the first failing spin.
\[
\begin{array}{lll}
 H' &\text{condition}& j\\ \hline
 C_m,\ m\ge3 & \text{no reversal} & m\\
 \mathsf T & \text{trivial data} & 6\\
 \mathsf T & \text{nontrivial data} & 12\\
 \mathsf O & \text{all data} & 12\\
 \mathsf I & \text{all data} & 30
\end{array}
\]
\end{main}

For finite $H'$ it suffices to test $j\le |H'|$. This spin cutoff is sharp at every order $|H'|\ge3$. No spin cutoff depending only on $G$, $\dim M$ and $q$ suffices even with all orbits principal and $G=\mathrm{SO}(3)$. Section~\ref{sec:algebra} develops the tests for a single shell. Section~\ref{sec:spin} uses them to prove the table.

\paragraph{Central tori.}
The classification survives the addition of a central torus $A$. A frequency is a continuous character $\nu:A\to S^1$, written additively, so $(-\nu)(a)=\nu(a)^{-1}$. We label a coefficient by its right translation frequency $\nu$. Its frequency for the left action on functions is $-\nu$. Choose a positive quadratic form $Q$ on the real span of the frequency lattice so that the product Casimir $j(j+1)+Q(\nu)$ separates the pairs $(j,\{\nu,-\nu\})$, as in Section~\ref{sec:spin}. The first failing spin is now the least $j$ for which a shell fails at some frequency.

\begin{main}\label{thm:J}
Let $G$ be a finite central quotient of $\mathrm{SU}(2)\times A$, where $A$ is any torus. Lift the action to the product and project the stabilizer and frame elements to $\mathrm{SO}(3)$ by the first factor. The exception table of Theorem~\ref{thm:I} still applies, including its first failing spins. In each exceptional case a shell at frequency zero fails at that first spin. For a torus acting alone, $G$-simplicity is generic.
\end{main}

The proof of Theorem~\ref{thm:J} in Section~\ref{sec:spin} shows why the first obstruction occurs at frequency zero. In particular a stabilizer that relates rotations to central translations can change the multiplicities at other frequencies without lowering this threshold.

\paragraph{Relation to previous work.}
For products on which $G$ acts trivially on the base and effectively on a homogeneous factor admitting a $G$-simple metric, Marrocos and Gomes \cite[Theorem 4.1 and Corollary 4.1]{MG} prove splitting and generic simplicity. Theorem~\ref{thm:A}(ii) needs only a principal chart. Cianci, Judge, Lin and Sutton \cite[Theorem 1.1(1)]{CJLS} treat free torus actions in positive codimension in the $C^\ell$ topology for $\ell\ge2$. We work directly in the smooth topology. The finite-group theorem of Morozov and Shelukhin \cite[Theorem 4]{MS} deals with zero-dimensional orbits, outside the positive-dimensional case. Their argument uses equivariant transversality. Section~\ref{sec:algebra} instead works with a scalar equation on an open part of the quotient, using the singularity of a fundamental solution to compare evaluations.

Brito and Marrocos \cite[Theorems 3 and 8]{BM} give a principal-bundle statement. Theorem 3 and the paragraph preceding Theorem 8 discuss Riemannian submersions with totally geodesic fibres. The space of metrics in the residual conclusion is less explicit. There is overlap with the free case of Theorem~\ref{thm:A}(i) if one uses all invariant metrics. Our proof permits varying the volume of the fibres and also applies when some stabilizers are nontrivial.

The distinction matters even over a circle. For a Riemannian submersion $\pi$ with totally geodesic fibres, $\Delta(f\circ\pi)=(\Delta f)\circ\pi$. Indeed the horizontal trace of the Hessian lifts the trace on the base, and its vertical trace pairs the gradient with the negative mean curvature vector of the fibre, which vanishes. On a circle of length $l_0$ the sine and cosine of $2\pi t/l_0$ in arclength $t$ lift to two independent invariant functions of the same eigenvalue. This rules out simplicity within this restricted family on a principal bundle over a circle.

On compact irreducible symmetric spaces, Petrecca and R\"oser \cite[Theorems 4 and 2.5]{PR} give the rank-one criterion. Rank here is the maximal dimension of a flat totally geodesic submanifold. Lauret and Rossi Bertone \cite[Theorem 1.1]{LR} classify the simply connected, strongly isotropy irreducible spaces with almost effective action and irreducible eigenspaces. Here strong irreducibility refers to the identity component of the stabilizer, and almost effective means that the action has finite kernel. Their Theorem 4.2 and Remark 4.3 treat coincidences of Casimir eigenvalues, yielding infinitely many reducible eigenspaces under the stated weight hypotheses. Theorem~\ref{thm:C} gives unbounded length within individual eigenspaces, allows disconnected $K$ and leads to the statement for nontransitive actions in Theorem~\ref{thm:B}. The implication from transitivity on the tangent sphere to simplicity is classical \cite[Section 1]{LR}. We include a short radial proof.

For rank one, Schueth \cite[Theorem~4.1 and Corollary~4.10]{Sch} proves generic irreducibility on the groups themselves for left-invariant metrics. Petrecca and R\"oser \cite[Section~3.2]{PR} compute a dihedral quotient of $\mathrm{SO}(3)$. In Theorem~\ref{thm:I} the passage from the homogeneous spaces to all actions requires deciding when the discrete changes of frame split a repeated summand. In particular we have to treat the two endpoint conditions in the interval case, even when their reflections do not commute. Schueth \cite[Theorem~4.7 and Corollary~4.10]{Sch} also treats products of $\mathrm{SU}(2)$ and tori and their finite central quotients as group manifolds. Theorem~\ref{thm:J} allows arbitrary stabilizers for a single $\mathrm{SU}(2)$ factor with a central torus.

\section{Comparison with a principal orbit}\label{sec:pers}
Fix $G$ and $H$. Call a nonzero finite-dimensional real $G$-module \emph{admissible} if for every invariant metric on $F$ it embeds into a single real eigenspace for that metric, and if, in case $H=\{e\}$, it is also irreducible. Embeddings here and below are equivariant linear injections. Every nonzero submodule of an admissible module is admissible, and the one-dimensional trivial module is admissible. We prove generic admissibility first, postponing the eigenvalue estimate. This formulation deals with every orbit metric in one Baire argument.

On a closed Riemannian manifold we use the real $L^2$ inner product $(u,v)_g=\int_M uv\,\dd\vol_g$ and the Dirichlet form
$\mathcal E_g(u,v)=\int_M\langle\dd u,\dd v\rangle_g\,\dd\vol_g$.
Write $H^k$ for functions with weak derivatives through order $k$ in $L^2$, defined using a finite smooth atlas and a partition of unity. The Laplacian has self-adjoint domain $H^2$, form domain $H^1$, compact resolvent and a complete orthonormal basis of smooth eigenfunctions \cite[Theorems 44 and 57, pp.~68 and 85]{Can}. We use strong unique continuation. A scalar eigenfunction vanishing to infinite order at one point of a connected manifold vanishes identically. On every sufficiently small relatively compact coordinate ball the principal matrix of $-\Delta_g$ is smooth and uniformly positive definite. The smooth first-order coefficients and the eigenvalue term are locally bounded, so the equation satisfies the differential inequality of \cite[pp.~235--236]{Ar}. The local conclusion propagates through overlapping balls. In particular, vanishing on a nonempty open set suffices.

Let $\dd z$ denote Haar probability measure on $G$. For a function $f$ write
$\av f(x)=\int_G f(zx)\,\dd z$.
For a real endomorphism $C$ on a Euclidean space of dimension $p>0$, put
$\tf C=C-(\tr C/p)I$, with $I$ the identity. We call $C$ scalar when $\tf C=0$. Stars denote adjoints. In a matrix of functions indexed by an orthonormal basis $(e_i)_{i=1}^p$, both indices range from $1$ to $p$.

\begin{lemma}[Persistence]\label{lem:pers}
Suppose $n\ge2$ and metrics with all eigenspaces admissible are not residual in $\G$. There is a fixed inadmissible orthogonal $G$-module $E$ with orthonormal basis $(e_i)_{i=1}^p$, $p=\dim E$, such that for each $g\in\G$ some $\lambda>0$ admits a $G$-equivariant isometry $T:E\to E_\lambda(g)$ with
\begin{equation}\label{eq:gram}
 \tf\!\left[\big(\av(u_i u_j)(x)\big)_{i,j=1}^p\right]=0
 \qquad (u_i=Te_i,\ x\in M).
\end{equation}
For metrics bounded above and below by fixed positive multiples of a reference metric, the choices can be made with $\lambda\in[a,b]$ for fixed $0<a\le b<\infty$.
\end{lemma}
\begin{proof}
For each integer $m\ge1$ require admissibility of all eigenspaces meeting the first $m$ positive eigenvalues counted with multiplicity. This is open. To see continuity of an isolated spectral projection, fix the $L^2$ space by the unitary density change described below. The operators vary continuously from $H^2$ to $L^2$ by their coordinate expressions. On a compact contour in the resolvent set the inverse varies continuously from $L^2$ to $H^2$ by the bounded inverse theorem and the Neumann series. Integrating the resolvent around the contour gives the projection, as follows by applying the integral to the eigenbasis. Projections at distance less than one restrict to injections of each range into the other. These maps intertwine the actions, so each new eigenspace in the cluster embeds into the old one and inherits admissibility. The min--max characterization applied to uniformly close metrics keeps the first $m$ positive eigenvalues within the chosen clusters.

Since constants form a single trivial module, some such open set fails to be dense. Take a nonempty open set where its requirement always fails. Shrink it so a fixed cutoff outside the spectrum includes the first $m$ positive eigenvalues and the number below it is constant. Choose a metric maximizing the number of distinct eigenvalues below the cutoff. In a neighborhood of this metric none of its separated clusters can split. Choose an inadmissible positive cluster and let $E$ be its representation.

At any metric in this neighborhood choose an orthonormal basis $(u_i)$ of this cluster. Vary the metric by $e^{2tf}g$ for an arbitrary smooth invariant $f$. The contour projection and orthonormalization give differentiable bases locally. In the weak eigenvalue equation derivatives of the basis cancel, leaving
\[
 \dot\lambda I=
 \left(\int_M f\big((n-2)\langle\dd u_i,\dd u_j\rangle_g-n\lambda u_i u_j\big)\,\dd\vol_g\right)_{ij}.
\]
Indeed the density scales by $e^{ntf}$ and the inverse metric by $e^{-2tf}$. Since $\Delta_g(u_i u_j)=2\lambda u_i u_j-2\langle\dd u_i,\dd u_j\rangle_g$ and $\av$ commutes with $\Delta_g$, taking trace-free parts and testing with all invariant $f$ gives
\[
 \big((n-2)\Delta_g/2+2\lambda\big)\tf\!\left[\big(\av(u_i u_j)\big)_{i,j=1}^p\right]=0.
\]
Each entry is invariant. Positivity, including when $n=2$, proves \eqref{eq:gram}.

Fix $g_0$ in this neighborhood and an arbitrary endpoint $g$. Along $g_t=(1-t)g_0+tg$ multiply functions by $(\dd\vol_{g_t}/\dd\vol_{g_0})^{1/2}$ to identify $L^2(g_t)$ with $L^2(g_0)$. The conjugated Laplacians form a real analytic family on the common domain $H^2$ by the local coefficient formula, on an open interval containing $[0,1]$. We may reparametrize a slightly larger interval analytically by the real line. Rellich's theorem in \cite[Theorem (A)]{KM} supplies analytic orthonormal eigenbranches. For the conjugated operator $A_t$ these branches are analytic also in $H^2$. Indeed, $(1+A_t)^{-1}:L^2\to H^2$ depends analytically on $t$ by inversion, and $u_t=(1+\lambda_t)(1+A_t)^{-1}u_t$ for each branch. Those starting in the cluster have identical eigenvalue near zero and hence throughout. Keep just their span even at a crossing. Its projection commutes with $G$ by analytic continuation. The same applies to complex conjugation if one works on the complexification, so projection of a real basis and Gram--Schmidt give local real analytic frames. The real representation stays fixed by continuity of projections.

After undoing the density change, the identity continues in $L^1$ since multiplication $L^2\times L^2\to L^1$ is continuous bilinear. Local frames suffice since the identity is invariant under orthogonal changes of basis. Smoothness in space yields the pointwise identity at the endpoint. An equivariant isometry exists there by polar decomposition of an intertwining isomorphism.

Finally uniform equivalence bounds $|g_t^{-1}\dot g_t|$ independently of the endpoint. The absolute derivatives of the mass and energy of any fixed function are therefore bounded by constants times the respective forms. Differentiating the weak equation on a normalized branch gives $|\dot\lambda|\le C\lambda$ with uniform $C$. Integration proves the bound, independently of spatial derivatives~of~$g$.
\end{proof}

\paragraph{One transverse direction.}
A single orbit Laplacian may have reducible eigenspaces. We shall use many different Laplacians on the same short interval. Their powers will test the same pair of maps, which is what allows the argument to work for a trivial stabilizer.
    
Suppose $q=1$ and generic admissibility fails. We work in a principal chart $I\times F$ with $I$ an open interval. Write $d=\dim F\ge1$. Use the invariant probability measure $\dd y$ on $F$. Let $Y\subset C^\infty(F,\R)$, with its $L^2(\dd y)$ inner product, be the sum of the full isotypic components for the types of $E$ from Lemma~\ref{lem:pers}. Here a component is the span of all copies of one irreducible representation. On a transitive space every equivariant map from a finite-dimensional module into smooth functions is determined by the linear functional of evaluation at $eH$, so this span is finite dimensional. For an invariant metric $h$ on $F$, let $\dd\vol_h=v_h\,\dd y$ and $D_h=\Delta_h|_Y$. Equivariance makes $Y$ invariant under $D_h$.

On a subinterval give the tube the metric $\dd r^2+h(r)$. Restriction gives the intertwiner $U(r):E\to Y$, defined by $U(r)e=(Te)(r,\cdot)$. The orbit measure is the pushforward of Haar probability. Thus \eqref{eq:gram} says that $U(r)^*U(r)$ is scalar. With $P=v_{h(r)}U'$, the eigenvalue equation is
\begin{equation}\label{eq:ode}
 U'=v_{h(r)}^{-1}P\,,\qquad P'=v_{h(r)}(D_{h(r)}-\lambda)U\,.
\end{equation}
Indeed the radial part of the Laplacian is $-v_{h(r)}^{-1}\partial_r(v_{h(r)}\partial_r)$. The coefficients in \eqref{eq:ode} involve only the metric values. We can therefore change them rapidly while keeping the data nearly constant.

\begin{lemma}[Simultaneous compression]\label{lem:moments}
Under this failure assumption there exist two intertwiners $U,P:E\to Y$, not both zero, such that for $S=U$ and $S=P$,
\begin{equation}\label{eq:compression}
 S^*D_h^k S\text{ is scalar for every integer }k\ge0\text{ and every invariant metric }h\text{ on }F.
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathcal U$ be a relatively compact open ball in the space of invariant symmetric two-tensors on $F$ whose closure consists of positive definite tensors. Choose a dense sequence $(h_i,s_i)$ in $\mathcal U\times(1,2)$. For every sufficiently large integer $j$, take $j$ disjoint open intervals with disjoint closures in a segment of length $1/j$. On the $i$th interval prescribe $h(r)=s_i^2h_i$. Interpolate smoothly inside the positive cone, constant near the ends of each interval. Extend by fixed product regions and invariant cutoffs to $M$. The metrics are uniformly equivalent, so Lemma~\ref{lem:pers} provides $\lambda_j\in[a,b]$ and maps $T_j$.

Write $U_j,P_j$ for the data of the $j$th metric. At the segment's left end normalize the pair $(U_j,P_j)$ by a single scalar so its joint Hilbert--Schmidt norm is one. For a map $A$ from $E$ we use $\|A\|_{\mathrm{HS}}^2=\tr(A^*A)$ and add squared norms for a pair. Zero data would force vanishing on a tube by~\eqref{eq:ode}, contradicting unique continuation. The coefficients of~\eqref{eq:ode} are uniformly bounded on the fixed space. Integration and Gronwall's inequality show that the pair varies by $O(1/j)$ on the segment. Along a subsequence the pairs converge there uniformly to $(U,P)$ of norm one and $\lambda_j\to\lambda>0$.

On a constant interval $v_{s^2h}=s^dv_h$ and $D_{s^2h}=s^{-2}D_h$. Set $x=s^{-2}$ and $L=xD_h-\lambda_j$. There $U_j''=LU_j$. For $k\ge1$, the derivative of order $2k$ of $U_j^*U_j$ is
\begin{equation*}
 2^{2k-1}\big(U_j^*L^kU_j+(U_j')^*L^{k-1}U_j'\big)\,,
\end{equation*}
by summing the even and odd binomial coefficients separately. This matrix is scalar. Evaluate inside the interval of each fixed pair and pass to the limit. Density gives, for every pair, the scalarity of
\begin{equation}\label{eq:mom}
 U^*(xD_h-\lambda)^kU+x^d v_h^{-2}P^*(xD_h-\lambda)^{k-1}P\,.
\end{equation}
This uses the differential equation on each interval before taking limits, so convergence of high derivatives across the transitions is unnecessary.

Fix $h\in\mathcal U$. Since $s$ varies independently, the trace-free part of~\eqref{eq:mom} vanishes as a polynomial in $x$ on $(1/4,1)$. For $k\ge0$ write $A_k=\tf(U^*D_h^k U)$ and $B_k=v_h^{-2}\tf(P^*D_h^kP)$. We already have $A_0=0$. If $d\ge2$, the top coefficient of the trace-free part of~\eqref{eq:mom} in $x$ gives $B_{k-1}=0$ for every $k\ge1$. The remaining coefficient of $x^k$ gives $A_k=0$. For $d=1$ compare $x^k$ in the identities of orders $k$ and $k+1$ in~\eqref{eq:mom}. After dividing the latter coefficient by $-\lambda$ this yields
\begin{equation*}
 A_k+B_{k-1}=0\,,\qquad (k+1)A_k+kB_{k-1}=0\,.
\end{equation*}
It follows that all $A_k,B_k$ vanish. After removing $v_h^{-2}$ each identity is polynomial in the inverse metric at the base point. For $f,\psi\in Y$ the form of $D_h$ is $\int_F h^{-1}(\dd f,\dd \psi)\,\dd y$ and is linear in that inverse metric. A polynomial vanishing on a nonempty open subset of the space of $H$-invariant symmetric contravariant tensors vanishes everywhere on it. This proves \eqref{eq:compression}.
\end{proof}

\begin{proof}[Generic admissibility for $q=1$]
Choose a nonzero $S\in\{U,P\}$ in Lemma~\ref{lem:moments}. For any orthogonal projection $\Pi$ commuting with $G$, if $S^*\Pi S$ is scalar then $\Pi S$ is zero or injective, since $S^*\Pi S=(\Pi S)^*\Pi S$.

For any invariant metric $h$ each spectral projection of $D_h$ on $Y$ is a polynomial in $D_h$ by interpolation on the finite spectrum. By~\eqref{eq:compression} the preceding observation applies to each such projection. At least one gives a nonzero map since the projections sum to the identity. Thus $E$ embeds into a single eigenspace for each $h$.

It remains to show irreducibility when $H=\{e\}$. Identify $F$ with $G$ acted on by left translation. Right translations $R_z f(y)=f(yz)$ preserve $Y$. For $X$ in the Lie algebra, let $J_X$ be the derivative of $R_{\exp(tX)}$ at zero. By the polynomial identity above we may specialize the inverse metric at the identity to the rank-one tensor $X\otimes X$. The resulting operator is $D=-J_X^2$ on $Y$, since $J_X$ is skew-adjoint for Haar measure. By~\eqref{eq:compression} and the even exponential series, $S^*(R_z+R_{z^{-1}})S$ is scalar for every $z=\exp X$. Such elements exhaust the compact connected group. In fact a shortest geodesic from the identity for a bi-invariant metric lies on a one-parameter subgroup, since the covariant derivative of a left-invariant field along itself vanishes by the Koszul formula.

Decompose $Y$ orthogonally into irreducible real submodules for the left action. Each projection $\Pi$, extended by zero on $Y^\perp$, has a smooth real kernel $K(y,z)=k(y^{-1}z)$ by left invariance. Symmetry gives $k(z^{-1})=k(z)$. Consequently
\begin{equation*}
 \Pi=\tfrac12\int_G k(z)(R_z+R_{z^{-1}})\,\dd z\,.
\end{equation*}
Thus $S^*\Pi S$ is scalar for each summand. For at least one of them $\Pi S$ is nonzero, so $E$ embeds into a real irreducible module and is irreducible. In all cases we have proved admissibility, contradicting Lemma~\ref{lem:pers}.
\end{proof}

\paragraph{Separation of modes and induction.}
For higher orbit codimension we need a transverse manifold $N$ on which no eigenspace contains the inadmissible module. The group need not be transitive on this cross-section.

\begin{lemma}[Separation on a product interval]\label{lem:split}
Let $(N,h)$ be a closed Riemannian manifold with an isometric action of $G$. Let $G$ act trivially on an open interval $I$. On $I\times N$ with metric $\dd r^2+s^2h$, $s>0$ constant, let a nonzero finite-dimensional real orthogonal $G$-module $E$ that embeds into no eigenspace on $(N,h)$ map equivariantly by a linear map to smooth solutions of $\Delta u=\lambda u$, $\lambda>0$. Write $V(r):E\to L^2(N,h)$ for restriction. Suppose $V(r)^*V(r)$ is scalar for each $r$. For each eigenvalue $\mu$ of $\Delta_h$ let $V_\mu$ be the composition of $V$ with orthogonal projection onto its eigenspace. Then
\begin{align*}
 V_\mu&=0 &&(\mu>s^2\lambda)\,,\\
 \|V_\mu' e\|^2&=(\lambda-\mu/s^2)\|V_\mu e\|^2
 &&(\mu\le s^2\lambda,\ e\in E)\,.
\end{align*}
In the second case $\|V_\mu e\|$ is constant in $r$.
\end{lemma}
\begin{proof}
Put the origin inside the interval. The equation $V_\mu''=(\mu/s^2-\lambda)V_\mu$ gives three forms, with $A,B$ depending on $\mu$,
\begin{equation*}
 V_\mu(r)=
 \begin{cases}
 A e^{\rho r}+B e^{-\rho r},&\rho=\sqrt{\mu/s^2-\lambda}>0\,,\\
 A+rB,&\mu/s^2=\lambda\,,\\
 A\cos(\omega r)+B\sin(\omega r),&\omega=\sqrt{\lambda-\mu/s^2}>0\,.
 \end{cases}
\end{equation*}
Each of $A,B$ intertwines into the $\mu$-eigenspace and therefore has nonzero kernel. Here and in the following sums each distinct eigenvalue occurs once.

We separate the nonconstant coefficients of $\sum_\mu \tf(V_\mu^*V_\mu)=0$. For $[-c,c]$ inside the interval, solving the two endpoint equations for the exponential modes and using Parseval at $\pm c$ gives
\begin{equation*}
 \sum_{\rho>0}e^{2c\rho}\big(\|A\|_{\mathrm{HS}}^2+\|B\|_{\mathrm{HS}}^2\big)<\infty\,.
\end{equation*}
Indeed the rescaled two-by-two systems have off-diagonal entries $e^{-2c\rho}$ and uniformly bounded inverses, since for this fixed cylinder the positive $\rho$ have a positive minimum. In particular the resulting series of products converges normally on compact subsets of the strip below. Extend the real bilinear Gram expressions holomorphically to $|\operatorname{Re}r|<c$, using the bilinear transpose, with the real coefficient matrices fixed. The identity persists there. At $r=iy$ the exponential modes give a bounded, absolutely convergent Fourier series. The finitely many terms $e^{\pm2\omega y}$ therefore have zero trace-free coefficients, by successive comparison at either infinity. The nonconstant polynomial terms must also vanish. Averaging against $e^{\mp2i\rho y}$ on $[-L,L]$ as $L\to\infty$ now isolates each remaining nonzero frequency. Absolute summability justifies taking the mean term by term, and distinct $\mu$ give distinct positive $\rho$.

Thus for the exponential modes $A^*A$ and $B^*B$ are scalar, hence zero. At threshold $B^*B=0$ by the same argument. For the oscillatory modes $A^*A-B^*B$ and $A^*B+B^*A$ are scalar. Testing the first on $\ker A$ and $\ker B$ gives opposite weak signs, so it vanishes. Testing the second on $\ker A$ gives zero. The two norm identities follow by expansion.
\end{proof}

\begin{proof}[Generic admissibility for $q\ge2$]
Induct on the orbit codimension $q$. Suppose $q\ge2$ and generic admissibility holds for $q-1$. In a principal neighborhood $B^q\times F$, take an annulus $I\times N$ with $N=S^{q-1}\times F$ and $G$ acting only on $F$. This closed connected $N$ has the same principal orbit and orbit codimension $q-1$. By induction and the Baire property, it admits an invariant metric $h$ with all eigenspaces admissible. Put $d=\dim N$.

Suppose again that the conclusion fails. On the annulus prescribe
\begin{equation*}
 \dd r^2+s_\varepsilon(r)^2 h\,,
\end{equation*}
where $0$ lies inside $I$, $\varepsilon>0$ is sufficiently small and $s_\varepsilon$ is smooth, equal to $1$ to the left of $0$, equal to $2$ to the right of $\varepsilon$, and between $1$ and $2$ throughout. Use fixed cutoffs outside a smaller annulus to extend these metrics. Uniform equivalence and Lemma~\ref{lem:pers} give a fixed inadmissible module $E$ and $\lambda\in[a,b]$ uniformly. No eigenspace on $(N,h)$ can contain $E$, by inheritance of admissibility. For each constant piece, integrating~\eqref{eq:gram} over $(N,h)$ gives the scalar Gram hypothesis of Lemma~\ref{lem:split}, because its volume is invariant.

The angular projections remain fixed through the transition, since the angular operator is $s_\varepsilon^{-2}\Delta_h$. By unique continuation some mode on the left is nonzero. For each $\varepsilon$ choose such a $\mu\le\lambda$ and one input, rescaled so its projected solution $w$ satisfies $\|w(0)\|=1$. Set $p=s_\varepsilon^d w'$. Lemma~\ref{lem:split} gives $\|p(0)\|^2=\lambda-\mu$. On the transition the divergence formula gives
\begin{equation*}
 w'=s_\varepsilon^{-d}p\,,\qquad
 p'=s_\varepsilon^d(\mu/s_\varepsilon^2-\lambda)w\,.
\end{equation*}
As $0\le\mu\le b$, the system matrix has norm at most $C=\max\{1,2^d b\}$. With $z=(w,p)$, integration and Gronwall's inequality give
\[
 \|z(\varepsilon)-z(0)\|\le \sqrt{1+b}\,(\exp(C\varepsilon)-1).
\]
This estimate is independent of the chosen mode, eigenvalue and input. The same lemma on the right gives $\|p(\varepsilon)\|^2=4^d(\lambda-\mu/4)\|w(\varepsilon)\|^2$. Using $\mu\le\lambda$ for the lower bound and the estimate for $z$ for the upper bound gives, with $C'$ independent of $\varepsilon$,
\begin{equation*}
 0<3\cdot4^{d-1}a\le (4^d-1)\lambda-(4^{d-1}-1)\mu\le C'\varepsilon,
\end{equation*}
a contradiction as $\varepsilon\downarrow0$. This completes the induction.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:A}]
Take $g$ with all eigenspaces admissible and fix $h$. Choose a basis $X_1,\dots,X_N$ of the Lie algebra of $G$ and write $\mathcal X_j f$ for the derivative of $\exp(tX_j)\cdot f$ at $t=0$. The associated fields span every tangent space of $F$ by transitivity. By compactness there are constants $C_h,C_g>0$ such that pointwise on the respective manifolds
\[
 |\dd u|_h^2\le C_h\sum_j |\mathcal X_j u|^2,\qquad
 \sum_j |\mathcal X_j f|^2\le C_g|\dd f|_g^2.
\]
The second bound uses only boundedness of the fields on $M$. An embedding of $E_\lambda(g)$ into $E_\mu(F,h)$ can be made isometric for the volume inner products by polar decomposition. If a unit vector $f$ maps to $u$, the same map sends $\mathcal X_j f$ to $\mathcal X_j u$. Integrating the inequalities gives $\mu\le C_h C_g\lambda$. Assertion (i) is part of admissibility, and (ii) follows by using a simple orbit metric in~\eqref{eq:upper}.
\end{proof}

\section{Irreducible isotropy and the unit sphere criterion}\label{sec:cas}
We prove Theorem~\ref{thm:C}. On $X=G/K$ write $o=eK$. Transitivity on the tangent sphere makes a $K$-invariant eigenfunction locally radial. When transitivity fails, we show that either one representation occurs with large multiplicity or many distinct representations have the same eigenvalue.

\begin{lemma}\label{lem:radial}
On a connected compact homogeneous Riemannian manifold $G/K$ of dimension $m\ge2$, transitivity of $K$ on the unit sphere at $o$ implies $G$-simplicity.
\end{lemma}
\begin{proof}
A $K$-fixed eigenfunction with eigenvalue $\mu$ depends in a normal ball only on distance $r$ from $o$, by equivariance of the exponential map. Denote its radial value by $u(r)$ and the area of the geodesic sphere by $A(r)$. Integrating the equation over the ball gives
\[
 A(r)u'(r)=-\mu\int_0^r A(t)u(t)\,\dd t.
\]
In normal coordinates $A(r)/r^{m-1}$ tends to the area of the Euclidean unit sphere. If $u(0)=0$, integration once more gives
$\sup_{0\le t\le r}|u(t)|\le C\mu r^2\sup_{0\le t\le r}|u(t)|$ for small $r$, where $C$ is independent of $r$. Thus $u$ vanishes near $o$, and hence everywhere by unique continuation. Evaluation at $o$ is therefore injective on the fixed subspace. Every nonzero $G$-submodule contains a fixed vector nonzero at $o$, obtained by translating a nonzero function and averaging over $K$. Two orthogonal nonzero submodules would give two independent fixed vectors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Lemma~\ref{lem:radial} proves sufficiency. Suppose now that the action on the tangent sphere is not transitive. Put
\begin{equation*}
 s=\dim X-\max_{x\in X}\dim(Kx)\,.
\end{equation*}
The integer $s$ is the codimension of a principal orbit of the left $K$-action. A normal ball about $o$ meets the principal stratum and the exponential map identifies the action there with the linear action. An orbit of dimension $\dim X-1$ in this ball would fill a sphere, since it would be both open and closed in that connected sphere. Thus $s\ge2$.

Fix a maximal torus and positive roots. We use real weights, so a torus character of weight $\alpha$ has differential $i\alpha$, where $i^2=-1$. Let $\alpha$ range over the dominant weights in the character lattice of this torus. For the irreducible complex representation $V_\alpha$ of highest weight $\alpha$ put
\[
 m_\alpha=\dim_{\mathbb C}\{v\in V_\alpha:k v=v\text{ for every } k\in K\},
 \qquad \Gamma_X=\{\alpha:m_\alpha>0\}.
\]
We call members of $\Gamma_X$ occurring weights. Write $\rho$ for half the sum of positive roots. By the homogeneous spectral formula \cite[(1.1), (2.1)]{LR}, the copies of $V_\alpha$ in $L^2(X,\mathbb C)$ have multiplicity $m_\alpha$ and all lie at
\begin{equation}\label{eq:cas}
 C(\alpha)=\langle\alpha,\alpha+2\rho\rangle .
\end{equation}
Here the inner product is dual to the negative Killing form on the torus Lie algebra. Indeed, the multiplicity is the dimension of the fixed subspace in the dual module, equal to $m_\alpha$ by unitarity. The sum of negative squares of orthonormal invariant fields on $G$ restricts on right $K$-invariant functions to the quotient Laplacian, since the fibres are totally geodesic. This is the Casimir normalization in \eqref{eq:cas}. The inner product on weights is rational. In a basis of the torus Lie algebra integral for the exponential with period $2\pi$, the negative Killing form is a sum of products of integral root values by the root decomposition. Its inverse has rational entries.

A real irreducible module contributes at most two complex irreducible summands upon complexification. Indeed a complex irreducible submodule and its conjugate span a nonzero conjugation-stable subspace and hence the whole complexification. In particular, for every eigenvalue $\mu$,
\begin{equation}\label{eq:length}
 \frac12\sum_{C(\alpha)=\mu}m_\alpha
 \le\ell_G(E_\mu(X))\le \sum_{C(\alpha)=\mu}m_\alpha,\qquad
 \dim_{\mathbb C}(E_\mu(X)_{\mathbb C})^K=\sum_{C(\alpha)=\mu}m_\alpha^2 ,
\end{equation}
where the subscript $\mathbb C$ denotes complexification. The second identity follows by taking fixed vectors in each copy of $V_\alpha$. All sums over weights are restricted to $\Gamma_X$.

\smallskip
\noindent\textit{Weights on a line.}
Suppose the occurring weights span a line. There are only $O(T)$ such weights with $C(\alpha)\le T^2$ for $T\ge1$, by discreteness of the weight lattice and the bound $|\alpha+\rho|^2\le T^2+|\rho|^2$. In contrast, for some constant $c_0>0$ and all large $T$ we have
\begin{equation*}
 \sum_{C(\alpha)\le T^2}m_\alpha^2\ge c_0 T^s\,.
\end{equation*}
To see this, in a principal chart for $K$ take a closed coordinate cube in the base. It contains at least $c_1T^s$ disjoint balls of radius $1/T$ by a grid of spacing $3/T$. Translate and rescale a single nonzero smooth bump supported in the open unit ball and extend each function constantly along the compact orbits, by zero outside the chart. On the cube times the orbit the metric is uniformly comparable to a fixed product. Each squared norm is bounded below by a positive constant times $T^{-s}$ and each Dirichlet energy above by a constant times $T^{2-s}$. Disjointness gives the same bound $C_0T^2$ for the Rayleigh quotient of every nonzero linear combination. The spectral projections commute with $K$. If the fixed part below or at this cutoff had smaller dimension, a nonzero combination perpendicular to it would have strictly larger quotient by spectral expansion. Rescale $T$ by the fixed factor $C_0^{-1/2}$ and use~\eqref{eq:length}.

Since $s\ge2$, the multiplicities are unbounded. The first inequality in~\eqref{eq:length} proves the assertion in this case.

\smallskip
\noindent\textit{Two independent weights.}
The space $L^2(X)$ is infinite dimensional with finite multiplicities, so in the remaining case there are linearly independent $\beta_1,\beta_2\in\Gamma_X$. Every sum $\alpha=x_1\beta_1+x_2\beta_2$ with nonnegative integer coefficients occurs. Indeed, highest weight functions multiply~\cite[(1.3)]{LR}. Their product is nonzero by analyticity and connectedness, has the sum of the weights and is killed by the positive root operators by the product rule.

Write $x=(x_1,x_2)^t$, $Q=(\langle\beta_i,\beta_j\rangle)_{i,j=1}^2$ and $c=Q^{-1}(\langle\beta_i,\rho\rangle)_{i=1}^2$, with the last vector a column. The matrix $Q$ is positive definite. Both $Q$ and $c$ are rational by the lattice computation above, since $2\rho$ is a sum of roots. Then
\begin{equation*}
 C(\alpha)=(x+c)^t Q(x+c)-c^tQc\,.
\end{equation*}
We construct arbitrarily many positive integral pairs at one value of this expression. The idea is to use two integral matrices that expand the $Q$-norm equally and rotate in opposite directions. We choose them to map the translated lattice $\mathbb Z^2+c$ into itself.

Choose an integer $d\ge1$ with $dc\in\mathbb Z^2$. Let $J$ be a positive integral multiple of $Q^{-1}\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ with integral entries. Then $J^tQ=-QJ$ and $J^2=-aI$ for $a=\det J>0$. For a positive integer $m\equiv1\bmod d$ put
\begin{equation*}
 A_\pm=mI\pm dJ\,,\qquad A_\pm^t Q A_\pm=(m^2+d^2a)Q\,.
\end{equation*}
Both matrices are congruent to $I$ modulo $d$, so $A_\pm c-c$ is integral. In an oriented $Q$-orthonormal basis chosen so that $J/\sqrt a$ is a positive quarter turn, $A_\pm$ are dilations by $\sqrt{m^2+d^2a}$ followed by rotations through $\pm\theta_m$, where $\theta_m=\arctan(d\sqrt a/m)$.

Fix an integer $k\ge1$ and $w\in\mathbb Z^2$ such that $w+c$ has strictly positive coordinates. The $k+1$ vectors
\begin{equation*}
 x_j=A_+^j A_-^{k-j}(w+c)-c\,,\qquad 0\le j\le k\,,
\end{equation*}
are integral and have a common value of $(x_j+c)^tQ(x_j+c)$. For large $m$ they are distinct since their rotation angles $(2j-k)\theta_m$ are distinct modulo $2\pi$. They have positive coordinates since $m^{-k}x_j\to w+c$ for each $j$. The corresponding $k+1$ distinct weights therefore occur at one eigenvalue. By~\eqref{eq:length} its real eigenspace has at least $(k+1)/2$ irreducible summands.
\end{proof}

\paragraph{Transfer from a finite quotient.}
We prove Theorem~\ref{thm:B}. A local product chart alone need not identify functions on different orbits consistently. Passing to a finite quotient of the principal orbit removes this ambiguity. We show that each eigenspace on that quotient occurs inside an eigenspace on $M$, with a linear bound on the change of eigenvalue.

\begin{lemma}\label{lem:normalizer}
Under the hypotheses of Theorem~\ref{thm:B}, put $N=N_G(H)=\{z\in G:zHz^{-1}=H\}$. Then $N/H$ is finite. After factoring out the kernel on $F$, the group is semisimple and $F\to X=G/N$, $zH\mapsto zN$, is a finite Riemannian covering for the standard metrics. If $H$ is not transitive on the unit sphere in $T_{eH}F$, neither is $N$ on the corresponding sphere at $eN$.
\end{lemma}
\begin{proof}
The real $H$-module $T_{eH}F$ has dimension at least two and is irreducible, so it has no fixed vectors. The tangent space to $N/H$ at $eH$ consists of fixed vectors since $H$ is normal in $N$. Thus $N/H$ is discrete and compact. The connected centre of $G$ lies in $H$ and hence in the kernel $\bigcap_{z\in G}zHz^{-1}$ on $F$. Its removal together with the rest of this kernel leaves a compact connected group with semisimple Lie algebra. Both homogeneous spaces and their representation lengths are unchanged under this effective quotient, since the kernel lies in $H\subset N$. We use this quotient only on the orbits.

The subgroups have the same Lie algebra, so the standard metrics agree under the covering locally. Write $h_F$ for this metric on $F$. Every invariant metric on $F$ is proportional to $h_F$, since a positive self-adjoint intertwiner has invariant eigenspaces. If $N$ is transitive on the tangent sphere, that sphere is a finite union of $H$-orbits, via the differential of the covering. The distinct orbits are compact and disjoint. Connectedness forces just one.
\end{proof}

\begin{proposition}\label{prop:transfer}
Fix $g\in\mathcal G$ under the hypotheses of Theorem~\ref{thm:B} and give $X$ the preceding metric. There exist $A_g,B_g>0$ such that every real eigenspace $Y_\mu$ on $X$ of eigenvalue $\mu$ embeds $G$-equivariantly into some $E_\lambda(g)$ with $\lambda\le A_g+B_g\mu$.
\end{proposition}
\begin{proof}

On the principal stratum the map $p:M_0\to G/N$ sends a point $x$ with $G_x=zHz^{-1}$ to $zN$. Two choices of $z$ differ by right multiplication by an element of $N$. In an equivariant principal chart $B\times G/H$ this is the projection onto $G/N$. Every invariant metric there has the form
\[
 g_B+b^2 h_F,
\]
with $b>0$ on $B$ and $h_F$ the fixed orbit metric, since the tangent representation has no fixed vectors and is irreducible. For $u,v\in Y_\mu$ write $\widehat u=u\circ p$, $\widehat v=v\circ p$. For $f\in C^\infty(M,\R)$ define~on~$M_0$
\[
 P_{v,u}f=\widehat v\,\av(\widehat u f).
\]
Use invariant probability measures on $F$ and $X$, including for the norm on $Y_\mu$. Pullback from $X$ to $F$ is an isometry for these measures. In the chart, $P_{v,u}$ takes the fibre inner product with the pullback of $u$ and multiplies the resulting coefficient by the pullback of $v$. Fibrewise this map has rank at most one, with adjoint $P_{u,v}$. It commutes with base derivatives and the fibre Laplacian, since both lifted functions have the same fibre eigenvalue. Consequently $P_{v,u}$ and $P_{u,v}$ are adjoints for both the $L^2$ and Dirichlet forms on the principal stratum. In fact the horizontal and vertical forms are weighted by $b^{\dim F}$ and $b^{\dim F-2}$ respectively. In each seminorm the operator bound is $\|u\|\,\|v\|$, by Cauchy--Schwarz. For the vertical energy, one first projects to the $\mu$-eigenspace on $F$, where the energy is $\mu$ times the squared norm. These identities are fibrewise over the base and so hold on all of $M_0$.

\smallskip
\noindent\textit{Extension across the other orbits.}
We justify the form identities on $M$. In the slice at a point the local stratum corresponds to the fixed subspace, by \cite[Claim 3.96]{AB}. Thus at a nonprincipal stratum of codimension one the slice has a fixed subspace and one nontrivial sign direction. Its stabilizer $K$ has a normal subgroup of index two conjugate to $H$, the kernel on the slice. Conjugating to make this subgroup $H$ gives $K\subset N$. Thus $[z,\xi]\mapsto zN$ on the slice model $G\times_K V$ (the quotient of $G\times V$ by $(z,\xi)\sim(zk^{-1},k\xi)$ for $k\in K$, with $V$ a small normal ball) extends $p$ smoothly there. For smooth $f$, the function $P_{v,u}f$ extends smoothly across these strata by the same formula and compact group averaging.

The remaining strata form a closed set $Z$ of zero $(\dim M-1)$-dimensional Hausdorff measure by the orbit type stratification \cite[Theorem~3.102]{AB}. For smooth $f$, $P_{v,u}f$ is bounded and has square-integrable gradient off $Z$. This is enough for membership in $H^1(M)$. Indeed, cover $Z$ by finitely many small balls with sum of radii to the power $\dim M-1$ arbitrarily small. Cutoffs vanishing near $Z$ and equal to one away from the doubled balls then have gradients tending to zero in $L^1$. For example take a product of the individual cutoffs with gradients bounded by a constant times the reciprocal radius. In distributional integration by parts the error tends to zero by boundedness. The gradient off $Z$ therefore represents the weak derivative globally.

By density the maps are bounded on $H^1(M)$ and satisfy, with $\mathcal E$ the Dirichlet form,
\[
 \mathcal E(P_{v,u}f,h)=\mathcal E(f,P_{u,v}h),\qquad
 (P_{v,u}f,h)=(f,P_{u,v}h).
\]
In particular they preserve each Laplace eigenspace by the weak eigenvalue equation, as is seen by testing against the complete family of smooth eigenfunctions.

Choose a unit $u\in Y_\mu$. The orthogonal projection $P_{u,u}$ commutes with the spectral projections by the preceding identities. Take a fixed nonzero smooth function $\chi$ of compact support in the base of one principal chart. The function $f_0=\chi\widehat u$, extended by zero, lies in the range of $P_{u,u}$. Writing $d_F=\dim F$ and using $g_B$ for the base norms and integration, we obtain
\[
 \frac{\mathcal E(f_0,f_0)}{\|f_0\|^2}
 =\frac{\int_B (b^{d_F}|\dd\chi|^2+\mu b^{d_F-2}\chi^2)\,\dd\vol_{g_B}}
 {\int_B b^{d_F}\chi^2\,\dd\vol_{g_B}}
 = A_g+B_g\mu .
\]
Both constants are independent of $Y_\mu$ and $u$. Some nonzero spectral component $f$ of $f_0$ has eigenvalue $\lambda\le A_g+B_g\mu$ and satisfies $P_{u,u}f=f$. The map
\[
 Y_\mu\longrightarrow E_\lambda(g),\qquad v\longmapsto P_{v,u}f
\]
is equivariant since the averaged coefficient is invariant. Fibre integration gives $\|P_{v,u}f\|=\|v\|\,\|f\|$, proving injectivity. Varying $\chi$ also shows that $P_{u,u}$ has infinite rank. Thus each $Y_\mu$ embeds at infinitely many distinct eigenvalues if we drop the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Lemma~\ref{lem:radial} gives (d) $\Rightarrow$ (c). Theorem~\ref{thm:A} gives (c) $\Rightarrow$ (b), and the Baire property gives (b) $\Rightarrow$ (a). If (d) fails, Lemma~\ref{lem:normalizer} gives the same failure on $X=G/N$ after passing to the effective group on the orbit. By Theorem~\ref{thm:C} the real eigenspaces on $X$ have unbounded length. Pulling the representations back to $G$ preserves their length. For each $g\in\G$, Proposition~\ref{prop:transfer} embeds each of them into a single eigenspace on $M$. This proves unboundedness for that metric and rules out (a).
\end{proof}

\section{Separation within a Casimir eigenspace}\label{sec:algebra}
We now prepare the proof of Theorems~\ref{thm:I} and~\ref{thm:J}. When a symmetry type occurs several times on the same orbit, the way orbits fit together can separate the copies. We first describe the operators that detect these repetitions. Assume $d_F,q>0$ and allow arbitrary principal isotropy. Fix an $\operatorname{Ad}(G)$-invariant inner product on the Lie algebra of $G$. Write $h_0$ for its quotient metric on $F$ and
\[
 V=V(\mu)=E_\mu(F,h_0).
\]
We use the invariant probability measure $\dd y$ on $F$, so that $\dd\vol_h=v_h\,\dd y$ with $v_h=\vol(F,h)$. In this part $V(\mu)$ denotes an entire eigenspace, called a \emph{shell}, distinct from the complex highest weight notation $V_\alpha$. The sum of the negative squares of the infinitesimal action for an orthonormal basis is the Laplacian of $h_0$. Indeed at each point the map from the Lie algebra to the tangent space is a metric quotient, and the fields preserve volume. The same sum on $M$ is denoted by $\mathcal C$. It commutes with every invariant Laplacian. On each irreducible real representation it is scalar by self-adjointness. Write
\[
 E_{\lambda,\mu}(g)=\{f\in E_\lambda(g):\mathcal C f=\mu f\}.
\]
On each finite-dimensional $E_\lambda(g)$ the symmetric operator $\mathcal C$ can be diagonalized. This gives a complete joint eigenbasis in $L^2(M,g)$. In any principal chart a joint eigenfunction at $\mu$ takes values in $V$ as a function of the orbit variable, since $\mathcal C$ acts there by $\Delta_{h_0}$. Conversely, a function with fibre values in $V$ almost everywhere is orthogonal to every joint eigenfunction at a different Casimir eigenvalue. Indeed, the conditional measures on the orbits are invariant probabilities, and $M\setminus M_0$ has measure zero. Hence the closed sum of the $E_{\lambda,\mu}(g)$ over $\lambda$ is exactly the range of the fibrewise orthogonal projection onto $V$. This space and projection are independent of $g$ under the natural identification of functions. Spectral projections preserve this space, and invariant changes of density commute with the fibrewise projection. Thus Section~\ref{sec:pers} applies on each such space. By~\eqref{eq:upper} with $h=h_0$, generically each $E_\lambda(g)$ has only one $\mu$.

\paragraph{Frames and signs.}
Put $W=N_G(H)/H$. A frame of a principal orbit is a point fixed by $H$ on it, identifying $zH$ with its translate by $z$. The frame bundle $P=(M_0)^H$ over $B=M_0/G$ has structure group $W$ acting on frames from the left. For a frame $p$ put $f_p(zH)=f(zp)$. The orthogonal changes of fibre coordinates satisfy
\[
 f_{wp}=R_w f_p,\qquad (R_w u)(zH)=u(zwH),\qquad R_wR_v=R_{wv},
\]
with representatives in $N_G(H)$ understood. They commute with $G$. Write $D_h=\Delta_h|_V$ for any invariant orbit metric $h$. All $R_w$ and $D_h$ preserve $V$ by the Casimir description.

Retain the principal orbits and the nonprincipal strata of codimension one in $M$, writing $M_*$ for their union and $B_*=M_*/G$. At the latter strata the normal slice has one sign direction and a fixed hyperplane by \cite[Claim~3.96]{AB}. In a slice $G\times_K D$ with $D$ an open normal ball, the kernel on the slice is conjugate to $H$. Choose it to be $H$. Then $K/H=\{1,\sigma\}\subset W$ acts on $D$ by reflection. In particular $B_*$ is a manifold with boundary, with interior $B$. The complement of $M_*$ is closed and has zero $(n-1)$-dimensional Hausdorff measure by \cite[Theorem~3.102]{AB}. Thus $M_*$ is connected. In a convex coordinate ball one can join any two points of the complement of that null set by two segments missing the set, since its radial projection from either point has sphere measure zero. Chain overlapping balls to conclude. It follows also that $B$ is connected by pushing paths off the boundary in half-ball charts.

Fix a component $P_0$ of $P$ and let $D_0=\{w\in W:wP_0=P_0\}$. It contains the identity component $W^0$ and $P_0$ projects onto $B$ by path lifting. In each sign chart choose the frame $[e,y,t]$ for $t>0$ in $P_0$, where $t$ is normal to the reflecting hyperplane, translating the sheet by a constant if necessary. The frame for $-t$ differs by $\sigma$. Put
\[
 \Gamma=\langle D_0,\ \text{all such transported signs }\sigma\rangle\subset W .
\]
Different choices on the positive side conjugate a sign by an element of $D_0$. Changing the initial component conjugates the data. Since $W/W^0$ is finite, finitely many signs suffice.

Let $\mathcal A_\mu$ be the real unital algebra of operators on $V$ generated by all $D_h$ and by $R_w$ for $w\in\Gamma$. It is closed under adjoints. A nonzero orthogonal projection $p$ in it is primitive if the only orthogonal projections in the algebra with range in $pV$ are $0,p$. Splitting nonprimitive projections repeatedly expresses the identity as an orthogonal sum of primitive projections.

\begin{proposition}\label{thm:D}
Suppose $d_F>0$ and $q\ge2$. For generic $g$, each real eigenspace $E_\lambda(g)$ equals $E_{\lambda,\mu}(g)$ for a single $\mu$ and is isomorphic as a $G$-module to $pV(\mu)$ for some primitive projection $p\in\mathcal A_\mu$. For every invariant metric, each such module occurs as a submodule of some $E_{\lambda,\mu}(g)$ at the same $\mu$. Thus a $G$-simple metric exists exactly when all these modules are irreducible, and in this case $G$-simplicity is generic.
\end{proposition}

We prove necessity first. Each primitive range already occurs inside a single eigenspace for every metric. We then prove that for a generic metric these ranges account for the entire eigenspaces.

\begin{proposition}\label{prop:lower}
For every $g\in\G$, every $\mu$ and every primitive $p\in\mathcal A_\mu$, the module $pV$ embeds in some $E_{\lambda,\mu}(g)$ with $\lambda\le C_g(1+\mu)$, with $C_g$ independent of $\mu,p$.
\end{proposition}
\begin{proof}
Let $\mathcal B=\mathcal A_\mu'$ denote the commutant, consisting of the maps commuting with the algebra. It contains the action of $G$. We have $\mathcal B'=\mathcal A_\mu$. Indeed for a basis $(e_i)$ of $V$ project $V^{\dim V}$ orthogonally onto $\{(a e_i)_i:a\in\mathcal A_\mu\}$. This subspace reduces the diagonal algebra since it is adjoint closed, so the projection has entries in $\mathcal B$. The diagonal action of any $T\in\mathcal B'$ preserves the range, whence $(Te_i)_i=(ae_i)_i$ for some $a$. In particular $pV$ is simple for $\mathcal B$, meaning that it has no proper nonzero $\mathcal B$-invariant subspace. The orthogonal projection onto any invariant subspace of $pV$ belongs to $\mathcal B'$ and lies under $p$.

Extend $b\in\mathcal B$ by zero on $V^\perp$ in $L^2(F)$ and act fibrewise in frames in $P_0$. These maps agree on overlaps by commutation with $D_0$ acting by right translations. They preserve smoothness in the principal part, by their finite smooth kernels in the fibre, and across the sign charts by commutation with the reflection. On the two-sided cover of such a chart the formula is smooth and respects the involution.

To check the Dirichlet form, an invariant metric on a principal chart gives a base metric, an invariant vertical metric $h(x)$ and horizontal lifts of base fields. Each lift differs from the coordinate lift by a $G$-invariant field on $F$, whose flow is a right translation in $W^0$ since every equivariant diffeomorphism of $F$ is a right translation. Thus horizontal differentiation commutes with $b$. The volume in a chart is base volume times the vertical volume $v_{h(x)}$ times invariant probability. Vertical energy is the quadratic form of $\Delta_{h(x)}$, which commutes with the extended $b$ and its adjoint. Consequently $b$ acts boundedly on mass and energy, with bound $\|b\|$ in each norm or seminorm, and the fibre adjoint is the adjoint for both forms.

For smooth input the output is bounded on $M_*$ by the fixed finite kernel. The cutoff argument of Proposition~\ref{prop:transfer} extends it to $H^1(M)$ with the same form identities. Density and the weak eigenvalue equation give commutation with the spectral projections.

Choose a fixed nonzero smooth bump $\chi$ compactly supported in a principal base chart with frame in $P_0$ and send $v\in pV$ to $\chi v$, extended by zero. This map intertwines $\mathcal B$. Comparison with a product using $h_0$ on the compact support bounds its Rayleigh quotients by $C_g(1+\mu)$. Some spectral projection up to this bound has nonzero composition with the map, so that composition is injective by simplicity for $\mathcal B$. It intertwines $G$ as well.
\end{proof}

\paragraph{Orbit codimension at least two.}
We prove Proposition~\ref{thm:D}. The additional base dimension lets us change a metric inside a small ball while retaining a connected region around it. We will use only finitely many disjoint balls at a time. On their exterior a scalar equation permits comparison of fibre values at different points.

\begin{lemma}\label{lem:flat}
If $q\ge2$, there is a connected open region $\Omega\subset B$ with a system of local frames in $P_0$ having locally constant transitions. The closed group of transports around its loops together with the transported signs at its boundary faces is $\Gamma$. In these frames a global invariant metric can be prescribed on the region in the form
\[
 g_B(x)+a(x)^2 h_0 ,
\]
where $a>0$ is smooth. On each of two disjoint open balls $g_B$ is Euclidean and $a$ is constant, with different values on the two balls. Near the selected sign faces the metric is product on the two-sided slice.
\end{lemma}
\begin{proof}
Choose a base vertex in $B$, a frame above it in $P_0$, and finitely many based loops in $B$ accounting for $D_0/W^0$. They exist by projecting paths in $P_0$ from one frame to its translates. Add paths to sign half-balls for a finite list of signs generating $\Gamma$ together with $D_0$, taking the paths normally into the faces. These sets can be carried by a finite embedded graph, up to homotopy of the paths. For instance take piecewise geodesic paths for an auxiliary metric flat near the chosen face points. Subdivide at intersections and merge overlapping segments. Isolated intersections of two compact geodesic segments are finite after this subdivision, since an accumulating intersection would give equal tangent lines and hence local coincidence by uniqueness. The same argument applies to self-intersections after splitting into short embedded arcs.

Add finitely many small cycles in an interior coordinate ball at the base vertex. Join them to this vertex by a tree so that each based cycle has one edge used by no other cycle or chosen path. This is possible already for $q=2$ by working in a sector disjoint from the previous edges. Thicken vertices to disjoint balls or half-balls and edges to tubes, with overlaps only at their ends. The graph and the slightly enlarged neighborhoods have compact closure in $B_*$. Use the chosen sign frames at the boundary vertices and the fixed frame at the base vertex. Over a tube choose a frame in $P_0$ and adjust it near each end to make its transition to the vertex frame constant. On a small overlap the correction is a smooth map near the identity after matching the value at one point, so its logarithm can be cut off independently at each end. Declaring these frames parallel gives flat transport. This transport along the original loops has the required components since changing a lift with fixed initial point changes its endpoint only by $W^0$.

The extra cycles have transport in $W^0$ since they contract in $B$. On an edge used only by this cycle change the frame by a path in $W^0$ constant at either end. This allows any prescribed transport in $W^0$ on that based cycle, since conjugation preserves $W^0$. Finitely many choices generate a dense subgroup of $W^0$. Indeed periodic directions span its Lie algebra, and an irrational turn on each of finitely many spanning circles suffices. Thus the closure of the loop group is $D_0$. Transporting the selected signs changes them only by conjugation by $D_0$.

The metric $h_0$ is invariant under all transitions. Choose the base metric and scale as stated, with product data even across the sign faces. On a slightly smaller thickening retaining the loops, paths and boundary half-balls, the specified metric extends to $M$ by invariant cutoffs in the larger thickening. Use the interior of the smaller one as $\Omega$.
\end{proof}

\paragraph{Choice of a spectral cluster.}
Fix $\mu$ and work on its space. Each nonzero shell eigenspace $E_{\lambda,\mu}(g)$ is a module for $\mathcal B$, by Proposition~\ref{prop:lower} and its proof. If it is simple for $\mathcal B$, then it is isomorphic to some $pV$. Indeed evaluation at a principal orbit in a frame in $P_0$ intertwines $\mathcal B$. Project by a primitive $p$ so that the composition is nonzero, using unique continuation and the decomposition of the identity. Both modules are simple.

It suffices to prove that generically each $E_{\lambda,\mu}(g)\ne0$ is isomorphic to one of the $pV$ as a $G$-module. We give the persistence argument carefully since simplicity for $\mathcal B$ depends on the metric-independent action of this larger algebra. Suppose simplicity for $\mathcal B$ is not residual in this shell. The argument of Lemma~\ref{lem:pers} up to analytic continuation of the representation gives a fixed nonsimple module occurring inside one eigenspace at every metric, at some positive eigenvalue in a common compact interval $[a_0,b_0]$ on any uniformly equivalent family. Apply the analytic perturbation theorem on the fixed $\mu$-space with domain its intersection with $H^2$. Indeed the volume density change is invariant, so commutes with $\mathcal B$. Every spectral projection in this shell commutes with $\mathcal B$ and the continued projection does so by analyticity. In the openness argument an orthogonal invariant splitting of a simple cluster is impossible. Constants, if present, are simple. No averaged identity is required for this continuation.

Use the metric of Lemma~\ref{lem:flat} as reference. Allow all finite lists of pairwise disjoint closed coordinate balls contained in $\Omega$, including the empty list. For each list permit smooth invariant changes compactly supported over the interiors of its balls, keeping the metric strictly between half and twice the reference. Require that each of the two Euclidean balls contain a nonempty open patch outside the union of the closed balls. The exterior $\Omega'$ of the closed balls is connected, since paths can be detoured around balls when $q\ge2$. The original transports can still be realized there by these detours since the connection in the unmodified region is the restriction of a flat one on $\Omega$. The sign charts can be shrunk.

Use the relative $C^\infty$ topology on the union of these families. Choose a cutoff above $b_0$ off the spectrum of one such metric and restrict to a neighborhood where the number of eigenvalues below it counted with multiplicity in this shell is fixed. Within this family maximize the number of distinct eigenvalues below the cutoff. Restrict further so those clusters stay separated. None can split in this family, and at least one positive cluster is nonsimple for $\mathcal B$. Denote it by $E$ and its eigenvalue by $\lambda$. Identify the moving cluster with a fixed Euclidean space $E$ by the spectral projection followed by isometric normalization. These identifications intertwine $\mathcal B$ since the projection, density change and positive normalization commute with $\mathcal B$.

Write $U(x):E\to V$ for evaluation in parallel orbit frames. Work on the universal cover of $\Omega'$ with one initial frame and put
\[
 S=\operatorname{span}_{\R}\{U(x): x\text{ on this cover}\}\subset\operatorname{Hom}_{\R}(E,V).
\]
Maximize $\dim S$ over all permitted pairs of a metric in this neighborhood and a finite list of balls, allowing the list to grow. This integer is bounded. Over the exterior, every entry of $U$ satisfies the same scalar elliptic equation
\begin{equation}\label{eq:exterior}
 -a^{-d_F}\operatorname{div}_{g_B}(a^{d_F}\nabla_{g_B} U)
       +(\mu a^{-2}-\lambda)U=0 .
\end{equation}
Thus the values in any open patch of the cover already span $S$, by scalar unique continuation applied to linear functionals. This applies with the smooth lower order terms in~\eqref{eq:exterior} by \cite[pp.~235--236]{Ar}. Fix a maximizing pair and choose a lifted exterior patch carrying a basis of evaluations, leaving open subsets of both Euclidean balls available for further variations. When one more sufficiently small closed ball is removed away from that patch, the span at the unchanged metric is therefore the same, with compatible initial frame. Under a small smooth perturbation in that ball the span varies smoothly and has constant dimension. Indeed the chosen basis of evaluations remains independent by continuity and the maximum cannot increase. Frames of the spectral cluster may be chosen smoothly by projections and orthonormalization, also in spatial smooth norms by elliptic regularity.

\begin{lemma}\label{lem:polar}
For every $A\in S$, the endomorphism $A^*A$ of $E$ is scalar.
\end{lemma}
\begin{proof}
Choose an untouched Euclidean patch of constant scale $a$ on which
\[
 \eta=\big(1+(q-2)/d_F\big)\mu a^{-2}-\lambda\ne0 .
\]
The two scales and $\lambda>0$ ensure this choice. For $\psi$ smooth and compactly supported in a small ball there, scale the base metric by $e^{2t\psi}$ and the vertical metric by $e^{-2(q-2)t\psi/d_F}$. The horizontal Dirichlet density stays fixed, the mass density is multiplied by $e^{2t\psi}$ and the vertical energy density by $e^{2(1+(q-2)/d_F)t\psi}$. Since the cluster cannot split, differentiation of the weak equation gives
\[
 \dot\lambda I=2\eta a^{d_F}\vol(F,h_0)\int\psi(x) U(x)^*U(x)\,\dd x .
\]
Thus $U(x)^*U(x)$ is scalar in the patch. At the perturbed metric this same assertion holds outside the new closed ball in the patch, by using a further ball there and $\eta_t\ne0$ for small $t$.

Fix $y$ in the patch. Take unit-integral nonnegative $\psi$ tending to a point mass at $y$ with the new balls shrinking to $y$. For an orthonormal basis $(e_i)$ of $E$, let $u_i(t)$ be the global eigenfunctions whose local expressions are $U_t(x)e_i$. Choose the differentiated eigenframe with its component in $E$ prescribed by differentiating orthonormality and taking zero skew part. These components converge since they are integrals of smooth products against $\psi$, as does $\dot\lambda$. In the original metric the derivatives solve in the shell
\[
 (\Delta_g-\lambda)\dot u_i=\dot\lambda u_i-2\eta\psi u_i,\qquad u_i=u_i(0).
\]
Here the last term denotes the corresponding functions on the product patch, extended by zero. The formula follows from the same weak variation since the horizontal form is fixed. The derivatives converge in distributions and smoothly locally away from the fibre over $y$. Indeed on the orthogonal complement of the eigenspace the reduced inverse maps smooth functions continuously to smooth functions by elliptic regularity, hence acts by duality on distributions. One may use the full reduced inverse since the right side is in this shell. The approximating measures are bounded in a fixed negative Sobolev norm by Sobolev embedding, and interior estimates applied repeatedly give smooth convergence away from the source.

On a smaller patch, pass to the local columns $\dot U(x)e_i$. The constant density $a^{d_F}\vol(F,h_0)$ cancels from the weak equation, so the source in base coordinates is $-2\eta\delta_y U(y)$ up to a smooth term. The matrix limit therefore has the form
\[
 -2\eta\,\Phi(x-y)U(y)+U_0(x),
\]
where $U_0$ is smooth by elliptic regularity and $\Phi$ is a local fundamental solution of $-\sum_i\partial_i^2+\mu a^{-2}-\lambda$ on $\R^q$. It has leading term a nonzero constant times $|x|^{2-q}$ if $q>2$, or $\log |x|$ if $q=2$. To see this, take the regular radial solution $f$ with $f(0)=1$, given by the even power series of the radial equation. A second solution is $f(r)\int_r^{r_0} t^{1-q}f(t)^{-2}\,\dd t$ for small $r_0$. Its flux supplies the nonzero normalization for the point source.

Differentiating scalarity at exterior points and passing to the limit shows that $\Phi(x-y)$ times
\[
 B_y(x)=\tf\big(U(x)^*U(y)+U(y)^*U(x)\big)
\]
extends smoothly across $y$. Each entry of $B_y$ solves the constant coefficient scalar equation in the patch. If it has a first nonzero Taylor term $P_m$ at $y$, this is a harmonic homogeneous polynomial of degree $m$. For $q=2$ the logarithm precludes smoothness on a line where $P_m$ is nonzero. For $q>2$ the leading term of the product has degree $m+2-q$. A negative degree is impossible. Otherwise its restriction to the unit sphere would agree up to a nonzero factor with $P_m$ and also with a polynomial homogeneous of degree $m+2-q<m$, contrary to orthogonality of spherical harmonics. Vanishing to infinite order implies local vanishing by unique continuation. Thus $B_y=0$ throughout the patch for every $y$ there. Polarizing linear combinations of evaluations proves the lemma since this patch spans $S$.
\end{proof}

\begin{lemma}\label{lem:invar}
The space $S$ is invariant under left composition by $\mathcal A_\mu$.
\end{lemma}
\begin{proof}
Loop transport preserves $S$ by its definition on the cover. In a sign chart the lifted evaluations solve the same smooth scalar equation across the reflecting face in the parallel frame. Every linear functional vanishing on $S$ on the positive side vanishes on the other side by unique continuation. Reflection there acts by the transported $R_\sigma$ on values, and the positive patch spans $S$. Lemma~\ref{lem:flat} gives invariance under $\Gamma$.

Take a small ball with closure in a constant product patch and vary the vertical inverse metric there with derivative $\psi k$, where $k$ is an arbitrary invariant symmetric contravariant tensor trace-free relative to the orbit metric and $\psi$ is an arbitrary test function in the ball. The first volume variation is zero. The derivative of the orbit Laplacian is $\psi D(k)$, where $\langle D(k)f,b\rangle=\int_F k(\dd f,\dd b)\,\dd y$ for $f,b\in V$, by the inverse metric formula in Lemma~\ref{lem:moments}. For a linear functional $\ell$ vanishing on $S$ take smoothly varying $\ell_t$ vanishing on the exterior spans $S_t$ as above. In the original product patch the function
\[
 w=\ell(\dot U)+\dot\ell(U)
\]
vanishes outside the new ball and satisfies
\[
 \left(-\sum_i\partial_i^2+\mu a^{-2}-\lambda\right)w
 =-\psi\,\ell(D(k)U)
\]
since $\ell(U)=0$. Test against a scalar solution of the homogeneous equation nonzero on the ball, for instance the regular radial solution on a sufficiently small ball. Integrate over a slightly larger ball in the patch. There is no boundary term since $w$ vanishes in a collar. As $\psi$ varies we obtain $\ell(D(k)U)=0$ there. Such evaluations span $S$. The trace direction acts by a scalar, so all $D_h$ preserve $S$, proving the claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:D}]
Some $U(x)$ is nonzero by unique continuation. Choose a primitive $p$ with $pU(x)\ne0$. By Lemmas~\ref{lem:polar} and~\ref{lem:invar} this map is injective as its squared Gram operator is scalar. It intertwines $\mathcal B$ by the fibrewise action in Proposition~\ref{prop:lower}. Thus the nonsimple $E$ embeds into the simple $pV$, a contradiction. Intersect the resulting residual sets over the countably many $\mu$ and use Theorem~\ref{thm:A} to exclude eigenvalues shared by different shells. The lower assertion is Proposition~\ref{prop:lower}.
\end{proof}

\paragraph{Boundary data in orbit codimension one.}
The orbit space now has dimension one. The values and normal derivatives of an eigenfunction must match at the cut of a circle or meet a boundary condition at each end of an interval. We encode both requirements as intersections of linear spaces.

For $q=1$ the quotient is a circle or an interval. Use a frame on the cut circle or over the interior of the interval, radial at interval ends in fixed slice coordinates. Let $Z=V(\mu)\oplus V(\mu)$ with entries called value and flux. Both fluxes are directed along the increasing base coordinate, with the formula in~\eqref{eq:transfer} and the paragraph preceding it. We order the two copies of $Z$ by initial and final point. On each copy of $Z$, rotation through $\theta$ acts by the usual two-by-two rotation matrix on the ordered pair $(u,p)$ of value and flux. The boundary space $\mathcal D\subset Z\oplus Z$ of initial and final data is as follows.
\begin{itemize}
\item On a circle, if the final frame is $w$ times the initial frame under the left $W$-action, use the graph of $L=\operatorname{diag}(R_w,R_w)$, namely $\{(z,Lz):z\in Z\}$.
\item On an interval take the product of one space at each end. At an orbit of codimension at least two use $V(\mu)\oplus0$. At a hypersurface with sign $\sigma$ in the chosen frame use $\ker(R_\sigma-I)\oplus\ker(R_\sigma+I)$. The horizontal space at a higher codimension end is a reference space. Lemma~\ref{lem:cap} explains how the actual endpoint data are incorporated into the transfer.
\end{itemize}

\begin{proposition}\label{thm:E}
Suppose $d_F>0$ and $q=1$. On each $V(\mu)$ perform the following test. On $V(\mu)\oplus V(\mu)$ take the group generated, with closure in the matrix topology, by
\begin{equation}\label{eq:gens}
 \begin{pmatrix}I&tI\\0&I\end{pmatrix},\quad
 \begin{pmatrix}I&0\\tA&I\end{pmatrix}\ (A=I\text{ or }D_h),\quad
 \begin{pmatrix}R_w&0\\0&R_w\end{pmatrix}\ (w\in W^0),
 \qquad t\in\R .
\end{equation}
For $T$ in this group rotate its graph by $-\theta$ in the input and $\theta$ in the output, and intersect it with the boundary space specified above. Call $T$ regular if the number of distinct angles modulo $\pi$ with nonzero intersection is maximal over the group. A $G$-simple metric exists if and only if, for each $\mu$, every nonzero intersection for every regular $T$ is an irreducible real $G$-module. In this case $G$-simplicity is generic.
\end{proposition}

Fix $V=V(\mu)$ and use $Z=V\oplus V$ with
\[
 J(u,p)=(-p,u),\quad \omega(z,z')=\langle Jz,z'\rangle,\quad
 R(\theta)=\exp(\theta J).
\]
Write $\mathcal L$ for the closed group in~\eqref{eq:gens}. It is connected and preserves $\omega$. The boundary space $\mathcal D$ defined above is Lagrangian in $Z\oplus Z$ for $-\omega\oplus\omega$, meaning it has half the dimension and the form vanishes on it. The same holds for the graph of $T\in\mathcal L$. We shall use
\[
 K(T,\theta)=\mathcal D\cap\operatorname{graph}\big(R(\theta)T R(\theta)\big).
\]
Indeed the double rotation of the graph gives the displayed graph, and $R(\theta)\in\mathcal L$ by the two scalar shears.

The one-dimensional orbit space is a circle of principal orbits or an interval with nonprincipal endpoints \cite[Section~1, (1.1)]{GZ}. This follows also from the slice theorem. Normal unit spheres at nonprincipal orbits have zero-dimensional quotient, giving the sign model for a zero-sphere and a transitive action for connected spheres. Use a fixed frame along the cut circle or open interval, taken radial in fixed slice coordinates near the ends of the interval. Such frames can be joined on the interval after changing the frame at one end by a constant in $W$. These choices specify the matching map or signs in $\mathcal D$. In particular the component of a circle transition is retained even if the connection is varied.

\paragraph{The interior equation.}
In a fixed frame write $l(t)>0$ for base length density, $h(t)$ for orbit metric and $\partial_t+C(t)$ for horizontal differentiation on functions. Here $C$ takes values in the infinitesimal right action of $W^0$, a space of skew-adjoint endomorphisms of $V$. All three coefficients can be prescribed independently on an interior subinterval, since the lift, base metric and orbit metric determine the invariant metric. For a function $u(t)$ with values in $V$, put $p=v_h l^{-1}(u'+Cu)$, the flux in the increasing direction. The mass density is $lv_h$ and the energy density is
\[
 v_h l^{-1}|u'+Cu|^2+lv_h\langle D_h u,u\rangle .
\]
Thus the equation for $z=(u,p)$ is
\begin{equation}\label{eq:transfer}
 z'=\big(l X_h(\lambda)-\operatorname{diag}(C,C)\big)z,\qquad
 X_h(\lambda)=
 \begin{pmatrix}0&v_h^{-1}I\\v_h(D_h-\lambda I)&0\end{pmatrix}.
\end{equation}
Transfers on compact interior intervals belong to $\mathcal L$, by approximation by products of exponentials of the three types of generators. Here and below the exponential of a sum is obtained by taking the limit of repeated products with step $1/k$ as $k\to\infty$. A circle requires just matching values and fluxes by the same orthogonal transition. At a sign end the value is even and the directed flux odd under the sign action in the two-sided chart. These conditions suffice, by reflection and uniqueness for the smooth two-sided equation. They remain valid with mixed metric terms since the horizontal lift has the same transformation law as the base direction.

\begin{lemma}\label{lem:cap}
Fix a reference metric and a bounded interval of spectral parameters. At an endpoint of codimension at least two choose a cap sufficiently short in terms of these choices. Throughout a neighborhood of the reference metric and the given range of parameters, the space of regular Cauchy data at the interior cut is $S(V\oplus0)$ for some $S\in\mathcal L$. The data space depends continuously on the metric and spectral parameter locally, and $S$ may be chosen locally continuously.
\end{lemma}
\begin{proof}
Use fixed normal disk coordinates of a reference invariant metric, with radial coordinate $t$ measured from the end and cut $t=c$. If the codimension is $k+1$, $k\ge1$, the mass is uniformly comparable to $t^k\,\dd t$ times invariant orbit probability. The Dirichlet form controls $\int t^k|u'|^2\,\dd t$ by comparison with the reference metric. These bounds hold also on $[\epsilon,c]$ and uniformly for nearby metrics. For zero outer trace,
\[
 \int_\epsilon^c t^k |u|^2\,\dd t\le C c^2\int_\epsilon^c t^k |u'|^2\,\dd t.
\]
Indeed use Cauchy--Schwarz on $\int_t^c u'(s)\,\dd s$ with weight $s^k$, then integrate $t^k\int_t^c s^{-k}\,\dd s$. This works also at $\epsilon=0$.

For small $c$ the energy minus $\lambda$ times the mass is therefore coercive on zero outer trace functions. For prescribed outer value in $V$ take a smooth extension supported near $c$ and solve for a zero trace correction by the coercive form theorem. On the full cap this gives the regular solution, smooth at the singular orbit by interior elliptic regularity. One can solve on the full space, since the forms and boundary problem preserve the Casimir decomposition by equivariance. The flux at the cut is a symmetric linear function of the value in the outward convention, by Green's identity. In either directed convention its graph is Lagrangian. The solutions vary continuously in $H^1$ with metric and parameter by the uniform coercivity. The flux varies continuously as well by testing the form against extensions of boundary data supported near the cut.

On the truncated cap impose natural Neumann data at $\epsilon$. The uniform coercive estimate gives bounded mass and energy for each fixed outer value, independently of $\epsilon$. On compact subannuli take a weak $H^1$ limit by a diagonal subsequence. It has the prescribed trace and finite energy. For clarity, the removed singular orbit has zero $H^1$ capacity here. A cutoff from zero to one between $\epsilon^2$ and $\epsilon$ linear in $\log t$ has squared gradient integral $O(1/|\log\epsilon|)$ since $k\ge1$. Integrating by parts with these cutoffs gives the global weak derivatives of the limit by Cauchy--Schwarz with its finite mass. Testing the equation with cutoff smooth tests gives the weak equation across the orbit by the same estimate with its finite energy. Uniqueness identifies the limit, and the fluxes converge by the preceding test near the outer boundary. This argument applies to every subsequence.

Truncated data spaces lie in the $\mathcal L$-orbit of $V\oplus0$ by~\eqref{eq:transfer}, using inverse transfer for the right cap. We explain why this orbit is compact. The closed matrix group $\mathcal L$ is stable under transpose. Indeed the transpose of an upper scalar shear is present and conjugating a lower shear by $R(\pi/2)$ gives the opposite upper shear. Its Lie algebra contains $\operatorname{diag}(I,-I)$ by the scalar shear bracket. For any Lie algebra element with lower left block $A$, the matrix having just this block belongs to the Lie algebra, by projecting onto the $-2$ eigenspace for the bracket with $\operatorname{diag}(I,-I)$. Subtract its transpose. This skew matrix induces the same tangent vector at $V\oplus0$ as the original element, since only the lower left block contributes. Hence the compact subgroup $\mathcal L\cap O(Z)$ has an open orbit there in the connected homogeneous orbit of $\mathcal L$. This compact orbit is closed there too, so is the whole orbit. Here we use the usual matrix Lie group and homogeneous space theorems. Equivalently the tangent calculation gives local sections by the submersion theorem on the group modulo the stabilizer. The compact orbit is embedded in the Grassmannian and admits these local sections. This proves both assertions.
\end{proof}

Consequently, near any fixed metric and positive parameter, the shell eigenspace is $G$-isomorphic to $K(T,0)$ for a continuous choice of $T\in\mathcal L$. For an interval take the interior transfer $T_0$ between cuts and set $T=S_+^{-1} T_0 S_-$, with the cap maps of Lemma~\ref{lem:cap}, taking identity at sign ends. At sign ends the regular equation extends up to the end. The maps commute with $G$, and matching values and directed flux glues the solutions by the weak equation. For a circle just use the full cut transfer. With the ends held fixed, changing a compact interior segment therefore changes $T$ by changing that segment's transfer between fixed left and right factors~in~$\mathcal L$.

\paragraph{Regular intersections.}
We prove that the matrix test detects precisely the obstructions to generic simplicity in one base dimension. Two facts are needed. At a fixed positive spectral parameter the interior transfers are dense in the indicated group. Moreover, on a suitable interior interval small metric variations give all local directions of the generated Lie algebra simultaneously for a compact range of positive parameters.

\begin{lemma}\label{lem:angle}
Regular $T$ form an open dense subset of $\mathcal L$. Near a regular $T$ the nonzero intersections move with their respective angles and have locally constant real $G$-module types. Replacing $T$ by $R(t)T R(t)$ shifts all angles by $-t$ and preserves regularity.
\end{lemma}
\begin{proof}
View $Z\oplus Z$ as a complex Euclidean space with multiplication by $i$ given by $\mathcal J=(-J,J)$. For a Lagrangian $L$ the orthogonal reflection $s_L$ fixing $L$ is complex conjugation relative to $L$, since $L^\perp=\mathcal JL$. The unitary
\[
 U_T=s_{\operatorname{graph}T}s_{\mathcal D}
\]
is real analytic in $T$ and commutes with $G$. Since $s_{\mathcal D}U_Ts_{\mathcal D}=U_T^{-1}$ and $s_{\mathcal D}$ is antilinear, each unitary eigenspace of $U_T$ is stable under $s_{\mathcal D}$. Rotating the graph replaces $U_T$ by $e^{2i\theta}U_T$. The fixed space of this rotated product is the complexification of $K(T,\theta)$. Indeed the product of the two conjugations fixes precisely the complex span of the common real vectors, as is seen by taking real and imaginary parts relative to the second conjugation. Thus the angles count distinct eigenvalues. Their number is the rank over $\mathbb C$ of the list $I,U_T,\ldots,U_T^{m-1}$, $m=2\dim_{\R}V$, by diagonalization. Maximal rank is open dense by analyticity on the connected group. Near such a point no separated eigenvalue can split. The spectral projections, also on the real parts for $s_{\mathcal D}$, vary continuously and preserve the representations. The angle shift is immediate from the definition.
\end{proof}

Write $\mathfrak l$ for the real Lie algebra generated by the infinitesimal generators in~\eqref{eq:gens}. We only need its own directions, even if one defines the matrix group using closure. The subgroup generated by its exponentials is dense in $\mathcal L$. Indeed it contains the listed one-parameter groups and $W^0$ acts through exponentials and their products. Conversely $\mathfrak l$ is in the Lie algebra of $\mathcal L$. It is stable under conjugation by all of $\mathcal L$, by continuity from the dense subgroup.

\begin{lemma}\label{lem:reach}
At any fixed $\lambda>0$, transfers across a compact interior segment with freely chosen smooth metric and prescribed metric germs at its ends are dense in $\mathcal L$.
\end{lemma}
\begin{proof}
For $s>0$, the three blocks in $X_{s^2h}(\lambda)$ have coefficients proportional to
\[
 s^{-d_F},\qquad s^{d_F-2},\qquad -\lambda s^{d_F}
\]
on the upper scalar block, the lower $D_h$ block and the lower identity block, respectively. If $d_F\ge2$ these powers separate by taking three scales in geometric progression. If $d_F=1$, we first obtain the lower scalar block and a combination of upper scalar and lower $D_h$. Their bracket gives a nonzero multiple of $\operatorname{diag}(I,-I)$, whose bracket with the combination separates the two blocks. Thus finitely many $X_h(\lambda)$ and a basis of connection directions generate $\mathfrak l$. One list of metrics works for all $\lambda>0$ since the span of the $D_h$ has a finite basis drawn from this family. Always include $h_0$ in the list, even for the zero shell.

Even with $h$ restricted to the open set $D_h<\lambda I$ the Lie algebra generated is the same. One can use the same finite list with each of its three scales taken sufficiently large, by $D_{s^2h}=s^{-2}D_h$. For such $h$, $\exp(t X_h)$ is conjugate to a product of plane rotations by diagonalizing $D_h$ and scaling the two coordinates in each plane. Its positive times approximate negative times by compactness, since differences of arbitrarily far apart positive integers can give group elements arbitrarily close to the identity. All positive times can be realized by choosing the base length. Pure connection exponentials can be approximated with arbitrarily small base length and fixed integrated connection. Products of finitely many such transfers can be concatenated on a fixed segment by reparametrizing the positive length density and connection. Smooth positive interpolation and end intervals with lengths tending to zero in the coordinate parameter approximate any fixed such product by continuous dependence of the equation in $L^1$. The closure therefore contains the subgroup generated by these one-parameter groups. Its closed subgroup Lie algebra contains $\mathfrak l$, giving the assertion.
\end{proof}

\begin{lemma}\label{lem:open}
Fix a compact interior segment and a reference metric. Allow changes there within sufficiently wide fixed bounds of uniform equivalence to that metric, as specified below. Given a compact interval $\mathcal I\subset(0,\infty)$, one can choose a smooth metric on the segment for which, for every $\lambda\in \mathcal I$, small smooth interior variations of the metric give transfers containing
\[
 T_0\exp Y,\qquad Y\in\mathfrak l\text{ near zero},
\]
where $T_0$ is the transfer before variation at that $\lambda$. The assertion holds on a neighborhood of the chosen metric. The equivalence bounds for the construction can be fixed before choosing $\mathcal I$.
\end{lemma}
\begin{proof}
On a smaller interval take $l=1$. Form all pairs $(h,C)$ with $h$ from the finite list in the first paragraph of the preceding proof, without the inequality $D_h<\lambda I$, and $C$ either zero or a member of a basis of the infinitesimal connection directions. Label each pair. First allow measurable coefficients taking each label on a set of positive measure in every open subinterval. To construct it, enumerate the pairs consisting of a rational subinterval and a label, and at each step put a compact nowhere dense set of positive measure in the remaining open part of that subinterval. Such a set is made by removing a dense open set of small measure from a closed interval. Assign all remaining points to the first label.

Write $P(t)$ for the fundamental solution with $P(t_0)=I$ at the left end $t_0$ of the smaller interval. It is absolutely continuous. The derivative of its endpoint transfer, multiplied on the left by the inverse transfer, is the integral of
\[
 P(t)^{-1}\big(\dot l(t) X_{h(t)}-\operatorname{diag}(\dot C(t),\dot C(t))\big)P(t),
\]
for variations of length density and connection of compact support. This follows by differentiating the integral equation. We claim this derivative is onto $\mathfrak l$. Suppose a linear functional annihilates all such integrals. Testing with arbitrary smooth functions annihilates the corresponding integrands almost everywhere. Thus it annihilates
$P(t)^{-1} A P(t)$ everywhere for every fixed generator $A$ from the finite list and every connection direction, by continuity and the positive-measure property. Differentiation almost everywhere on a set labelled $(h,C)$ gives the identity with $A$ replaced by $[A,X_h-\operatorname{diag}(C,C)]$, first on that set up to a null set, then everywhere. Using $C=0$ and subtracting gives separately the brackets with $X_h$ and with the connection directions. Iteration gives all nested brackets, which span the generated Lie algebra by the Jacobi identity. Evaluation at $t_0$ shows that the functional vanishes on $\mathfrak l$, proving surjectivity.

For each parameter finitely many variation functions suffice. By continuity and compactness a single finite collection suffices on $\mathcal I$. Smooth the bounded coefficients $h,C$ in $L^1$ by convolution, using fixed exterior interpolation. The convex hull of the orbit metrics stays positive definite. The fundamental solutions and the derivative integrals converge uniformly for $\lambda\in \mathcal I$ by the integral equation and Gronwall's inequality. The combined derivatives still span by compactness. The same is true on a neighborhood in the smooth topology. The list and all bounds for the metric coefficients and their inverses were independent of $\mathcal I$.

For precision, a smooth finite parameter change of the transfer $T$ near $T_0$ has $T^{-1}\dot T\in\mathfrak l$ along each parameter path, by the same integral formula and conjugation invariance. Locally $\log(T_0^{-1}T)\in\mathfrak l$. Indeed the left-translated differential of the exponential at $Y$ sends $B$ to $\int_0^1 e^{-sY}B e^{sY}\,\dd s$. It is invertible near zero and restricts to an isomorphism of $\mathfrak l$ there for $Y\in\mathfrak l$. Solving the differential equation for the logarithm along short parameter segments gives the assertion by uniqueness. Now apply the submersion theorem in $\mathfrak l$. Fixed transfers at either end do not affect the result by conjugation invariance.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:E}]
First suppose the test passes. Fix a shell. If irreducibility in this shell is not generic, the continuation argument of Lemma~\ref{lem:pers} on the shell gives a reducible submodule of some positive eigenspace for every metric, with $\lambda$ in a common compact $\mathcal I\subset(0,\infty)$ for a uniformly equivalent family. Use a family large enough to include the construction of Lemma~\ref{lem:open} with a neighborhood, which is possible by its last uniformity assertion. In that neighborhood maximize the number of distinct shell eigenvalues under a fixed cutoff above $\mathcal I$, first shrinking the neighborhood to keep the cutoff outside the spectrum. Some reducible cluster at $\lambda_0$ cannot split on a neighborhood. Hold the metric fixed off the interior segment.

At $\lambda_0$ the corresponding transfers, including the fixed factors from the ends, contain $T_0\exp Y$ for all small $Y\in\mathfrak l$. Every such transfer giving a nonzero intersection at zero angle must give the same reducible module, since it realizes an eigenvalue exactly at $\lambda_0$ for a nearby metric. Yet regular transfers occur arbitrarily close in this patch. Otherwise every maximal minor from Lemma~\ref{lem:angle} would vanish on the patch. By analyticity it would vanish on all $T_0\exp Y_1\cdots\exp Y_j$ for $Y_i\in\mathfrak l$ and every $j$, since small such products are in the patch by the logarithm argument above. Density gives a contradiction. For a regular transfer sufficiently close, some intersection angle is close to zero by continuity of unitary spectra. Apply the corresponding double rotation to bring it to zero. This stays in the patch by the same logarithm argument since $J\in\mathfrak l$ and conjugation preserves $\mathfrak l$. Regularity is preserved, contradicting the test. The countable intersection over shells and Theorem~\ref{thm:A} now give generic simplicity.

Conversely suppose a regular transfer has a reducible intersection. Rotate to make the angle zero and call the resulting transfer $T_*$. Fix the parameter $\lambda=1$ and fix smooth end data, choosing short caps as necessary. We show that this intersection can be realized at a nearby regular transfer at zero angle. Reserve a short interior segment with constant orbit metric $h$ satisfying $D_h<I$ and zero connection. Give it positive length $\tau$ and allow small changes of this length by varying $l$ in its interior. The whole transfer then has the form
\[
 T(s)=A\exp((\tau+s)X_h(1))B ,
\]
where $A$ is fixed and $B$ can be chosen densely in $\mathcal L$ using a separate segment by Lemma~\ref{lem:reach}. First choose an ideal $B$ giving $T(0)=T_*$.

The angle of this intersection varies with nonzero derivative at $s=0$. Indeed in the regular neighborhood it is smooth by the isolated unitary spectral projection of Lemma~\ref{lem:angle} and the trace on its range. Choose a smooth nonzero vector $v(s)$ in the corresponding real intersection. Write $\theta(s)$ for its angle with $\theta(0)=0$. Then
\[
 v(s)=e^{\theta(s)\mathcal J}(x(s),T(s)x(s))\in\mathcal D.
\]
Pair its derivative with $v(0)$ using $-\omega\oplus\omega$. The $x'$ terms cancel, so at zero
\[
 0=\theta'(0)|v(0)|^2+\omega(y,X_h(1)y),
 \qquad y=A^{-1}T_*x(0).
\]
The last form equals $v_h\langle (D_h-I)u,u\rangle-v_h^{-1}|p|^2$ for $y=(u,p)$ and is negative. Thus the angle changes sign. For an attainable $B$ sufficiently close to the ideal choice the sign change persists, so some small $s$ realizes the reducible intersection exactly.

For this metric the shell has a reducible eigenvalue at $1$. On a neighborhood of the metric and the parameter, the data of Lemma~\ref{lem:cap} can be chosen continuously through the representatives used here. Indeed, postmultiply each local section by a constant element of the stabilizer of $V\oplus0$ to match the chosen representative at the center. Every nearby shell eigenvalue must use the same angle branch to meet at zero, since all other angles are separated from zero. By regularity this branch has constant reducible module type. At least one nearby shell eigenvalue exists by continuity. Thus this fixed shell has a reducible eigenspace throughout an open set of metrics.

The continuation argument of Lemma~\ref{lem:pers} applies within this shell because the spectral projections preserve its Casimir space. It carries a reducible submodule to an eigenspace of every invariant metric, with the same Casimir eigenvalue $\mu$. Hence this shell fails and no $G$-simple metric exists.
\end{proof}

\paragraph{Trivial and transitive actions.}
If $d_F=0$, connectedness of $G$ makes every principal orbit a point. The action is trivial by density. Lemma~\ref{lem:pers} with admissibility meaning dimension one immediately yields generic simplicity, since a nonzero pointwise Gram matrix then has rank one. If $q=0$ the action is transitive. In that case one can test the $D_h$ themselves on each shell, in keeping with the homogeneous criterion of \cite[Proposition~1.8]{PR}. In fact an invariant metric with simple real $G$-modules as eigenspaces exists exactly when for each shell some $h$ has this property within that shell. On a single shell the condition is open by projections and dense if attainable by analytic continuation along line segments as in Lemma~\ref{lem:pers}. For two different shells, disjoint spectra are open dense since their characteristic polynomials have nonzero resultant at $h_0$ and depend polynomially on the inverse metric. Intersect these countably many open dense sets.

\paragraph{Finite calculations on a shell.}
On a shell the following procedure uses exact real arithmetic and zero tests. Its inputs are the representation matrices of $G$ and of the relevant frame group in orthonormal coordinates (infinitesimal generators and representatives of the components), a basis of the inverse metric parameters with the corresponding Laplace matrices, and the frame or boundary data of the relevant proposition.

\begin{proposition}\label{thm:G}
For $d_F>0$, each single shell test in Propositions~\ref{thm:D} and~\ref{thm:E} is decidable by finitely many linear algebra operations and polynomial identity tests on the input data. This also holds for the existence of an invariant metric with irreducible eigenspaces within a prescribed shell when $q=0$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{thm:G}]
The same comparison of two ranks works in all three cases. We first specify a real inner product space $U$ with an orthogonal $G$-action and a family of complex matrices $B$ on its complexification, depending on parameters in a connected real analytic manifold.
\begin{itemize}
\item For $q=0$ take $U=V$ and $B=D_h$ on the open cone of invariant inverse metrics.
\item For $q\ge2$ take $U=V$ and let $B$ run over the self-adjoint part of $\mathcal A_\mu$. The algebra is obtained by closing a linear span under multiplication. Use the derivatives of right translations for a basis of $\operatorname{Lie}(W)$ and one translation per component of $\Gamma$, along with $I$ and a basis of the span of the $D_h$. The derivatives lie in the algebra by limits, and their exponentials in the generated algebra by the power series and finite dimension. Thus they recover $W^0$. In both cases the Laplacians depend linearly on inverse metrics by their energy forms for the common invariant probability.
\item For $q=1$ take $U=\mathcal D$ and $B=U_T$ from Lemma~\ref{lem:angle}, with $T\in\mathcal L$. Here $U\otimes_{\R}\mathbb C$ is identified with $Z\oplus Z$ using $\mathcal J$. In an orthonormal basis of $U$, complex conjugation is $s_{\mathcal D}$, so $\overline B=B^{-1}=B^*$. Thus $B$ is complex symmetric and unitary.
\end{itemize}
In every case the real and imaginary parts of $B$ are commuting real symmetric operators commuting with $G$. Denote their nonzero joint eigenspaces on $U$ by $U_1,\ldots,U_{r(B)}$. In the last case these are exactly the nonzero $K(T,\theta)$ as real spaces in $\mathcal D$. Define
\[
 c(B)=\dim_{\R}\{Q\in\operatorname{End}_G(U):Q^*=Q,\ QB=BQ\}.
\]
Such maps preserve the joint eigenspaces, so $c(B)\ge r(B)$. Equality holds precisely when all the $U_i$ are irreducible, by the real spectral theorem and orthogonal projections onto submodules.

Put $r_*=\max_B r(B)$ and $c_*=\min_B c(B)$. The shell passes exactly when
\begin{equation}\label{eq:ranktest}
 c_*=r_* .
\end{equation}
Indeed $r(B)$ is the complex rank of the list of powers from $I$ through $B^{\dim_{\R}U-1}$, while $c(B)$ is a nullity of real linear equations. The extremal sets for both ranks are open dense by analyticity. At any point with $r(B)=r_*$, the joint eigenspaces have locally constant $G$-types by continuity of separated spectral projections, so $c(B)=c_*$ there. In particular $c_*\ge r_*$. If even one member has irreducible joint spaces, then $c_*\le c(B)=r(B)\le r_*$, proving equality. This proves the assertion for $q=0,1$. For $q\ge2$ the eigenspace projections at maximal $r(B)$ are primitive, since a proper subprojection would split off a new eigenvalue under a small perturbation. Conversely, if the eigenspaces of one such $B$ are irreducible, then for any primitive $p$ some eigenspace projection $P$ has $pPp\ne0$. Its restriction to $pV$ is scalar by primitivity, so $P$ embeds $pV$ in an irreducible module. This proves~\eqref{eq:ranktest} in this case too.

It remains to compute both extremal ranks. Commutation with $G$ uses only the infinitesimal generators and component representatives. For $q\ne1$ expand the minors in linear parameters and test their coefficients for zero, since any nonzero polynomial is nonzero somewhere in the open parameter domain. For $q=1$ the entries are rational in those of $T$, since the projection onto its graph is $C(C^*C)^{-1}C^*$ for the real column of blocks $C=\binom{I}{T}$, meaning $Cz=(z,Tz)$. The denominator never vanishes. Clear it and take real and imaginary parts.

Here is a finite identity test for a real polynomial $f$ in the entries of $T$ of degree at most $b$. On the space of all such polynomials use
\[
 \partial_X f(T)=\dd f_T(TX)
\]
for the finite list of infinitesimal generators $X$ in~\eqref{eq:gens}, using bases for the connection directions and the Laplacian span. These operators preserve the degree bound. In the dual start with evaluation at $I$ and repeatedly enlarge the span by its images under all $\partial_X^*$ until it stops growing, in at most $\binom{N^2+b}{b}$ enlargements for $N=\dim_{\R}Z$. The polynomial vanishes on $\mathcal L$ precisely when this final space annihilates it. Indeed the iterated derivatives give all Taylor coefficients, up to factorials, on every finite product of one-parameter subgroups at zero times. Vanishing there implies vanishing for all times by analyticity and then on the closure by continuity. Conversely all the iterated derivatives vanish for an identity on the group. Exponentials of the basis directions generate the same closed group by the Lie product formula. This proves finiteness, without an efficiency assertion.
\end{proof}

\paragraph{Separating the copies by projections.}
The next lemma lets us use just the orbit Laplacians to prove irreducibility on a shell. In codimension one the main point is that the endpoint conditions cannot force a repetition after the projections have separated the copies.

\begin{lemma}\label{lem:jordan}
Assume $d_F,q>0$. On a shell $V$ let $\mathcal S$ be the smallest real linear space containing $I$ and the $D_h$ and closed under $A\circ B=(AB+BA)/2$. Suppose $I$ is a sum of orthogonal projections in $\mathcal S$ with irreducible $G$-ranges. Then this shell passes the test of Proposition~\ref{thm:D} or~\ref{thm:E}, as appropriate.
\end{lemma}
\begin{proof}
Write $p_i$ for the projections in such a finite sum. For $q\ge2$ they belong to $\mathcal A_\mu$. If $p$ is primitive, every self-adjoint element of $p\mathcal A_\mu p$ is scalar on $pV$, by spectral projections. Some $p p_i p$ is nonzero there, hence $p_i$ is injective on $pV$. This proves irreducibility.

For $q=1$ use the infinitesimal generators on $Z$. Write $F_A$ for the matrix with sole block $A$ at lower left and $E_A$ for its upper right counterpart. Since
\[
 [E_I,F_A]=\operatorname{diag}(A,-A),\qquad
 [\operatorname{diag}(A,-A),F_B]=-2 F_{A\circ B}
\]
and $[\operatorname{diag}(A,-A),E_I]=2E_A$, the Lie algebra contains $F_A,E_A$ for every $A\in\mathcal S$.

Take a regular $T$ and an angle with nonzero intersection. Absorb its rotation into $T$ by Lemma~\ref{lem:angle}, so that the intersection is $K=K(T,0)$. For $X=F_{p_i}$ or $E_{p_i}$ vary $T$ to $T\exp(tX)$. The corresponding angle $\theta(t)$ starting at zero and the orthogonal projection onto the intersection are smooth near zero. Indeed the separated spectral projection of the unitary in Lemma~\ref{lem:angle} is smooth by contour integration, and the sole eigenvalue in this cluster is its trace against the unitary divided by its rank. Restrict the projection to the real form $\mathcal D$.

Thus each $(z,Tz)\in K$ extends to a smooth curve
\[
 (z(t),R(\theta(t))T\exp(tX) R(\theta(t))z(t))\in\mathcal D .
\]
Pair its derivative with $(z,Tz)$ by the symplectic form $\langle\mathcal J\,\cdot,\cdot\rangle$. The result vanishes since $\mathcal D$ is Lagrangian. The terms in $z'(0)$ cancel by symplecticity, giving
\[
 0=\theta'(0)(\|z\|^2+\|Tz\|^2)+\langle Jz,Xz\rangle .
\]
For $z=(u,v)$ the last term is $\|p_i u\|^2$ or $-\|p_i v\|^2$, respectively. At least one of these component maps is nonzero on $K$. For that choice the same angle derivative applies to every vector in $K$, so the map is injective. It intertwines $G$ and takes values in an irreducible module.
\end{proof}

\section{Rank one and central tori}\label{sec:spin}
We first return to the two bundles of Section~\ref{sec:intro}. The same calculation explains why the presence of a reflection governs the cyclic case in Theorem~\ref{thm:I}.

Let $G=\mathrm{SO}(3)$, and let $H=C_m$, $m\ge3$, consist of the $m$ rotations about a fixed axis through angles in $(2\pi/m)\mathbb Z$ modulo $2\pi$. Put $F=G/H$. The normalizer preserves the unoriented axis, so $W$ has a circle component and a second component reversing the axis. In the tangent space the axis and the perpendicular plane are inequivalent irreducible real $H$-modules. Hence every invariant inverse metric is determined by two positive coefficients, one on each summand.

Normalize $h_0$ using the three unit angular velocity generators as an orthonormal basis. Its shells on $F$ are indexed by degrees $j\ge0$ of the real spherical harmonics $\mathcal H_j$ on the unit two-sphere. Indeed these exhaust the irreducible representations of $\mathrm{SO}(3)$ over $\mathbb C$ after complexification, by the highest weight classification. The weights of the axial circle are the integers $-j,\ldots,j$, each once, by the rank-one weight string. The Casimir is $j(j+1)$ as on the unit sphere. The matrix coefficient decomposition on $G/H$ gives, on identifying $\mathcal H_j$ with its real dual by an invariant inner product,
\[
 V(j(j+1))\simeq\mathcal H_j\otimes(\mathcal H_j)^H .
\]
The second factor, on which right translation acts, is a line of weight zero and one real plane for each positive $k\le j$ divisible by $m$, pairing weights $k,-k$. On the summand indexed by $k$ the orbit Laplacian acts by
\[
 b\,j(j+1)+(a-b)k^2,
\]
where $a,b$ are the axial and transverse coefficients. This follows by writing the negative sum of squares on the group as $b$ times the Casimir plus $a-b$ times the negative square of the axial generator. The left-invariant metric on the group descends through the finite right action. In particular no invariant metric on $F$ is $G$-simple, since the plane for $j=k=m$ gives two copies.

Now take the following two bundles over the two-torus, with $G$ acting on the orbit factor. One is the product. For the second take a half-turn $w$ about a perpendicular axis and form
\[
 (\R^2\times F)/\mathbb Z^2,\qquad
 (r,s)\cdot(x,y,zH)=(x+r,y+s,zw^r H).
\]
These free properly discontinuous lattice actions give closed connected manifolds. There are no exceptional orbits. The product has $\Gamma=W^0$, and the twisted bundle has $\Gamma=W$ since a frame returns with the axis reversed along the first coordinate circle. The orbit Laplacians separate the $k$-blocks by interpolation using $a\ne b$. On a positive weight plane rotations generate the complex scalars as a real algebra, whose only nonzero orthogonal projection is the identity. Adding an axis reversal gives a reflection on that plane, since it conjugates rotations to their inverses. The two reflection lines and the rotations then generate the full real matrix algebra. On the zero weight line the algebra is scalar in both cases.

Consequently the product has an unavoidable repeated summand for every invariant metric, whereas the twisted bundle is generically $G$-simple by Proposition~\ref{thm:D}. Thus existence of a simple metric on $F$ is not necessary in Theorem~\ref{thm:A}. Even the diffeomorphism type of the principal homogeneous $G$-space does not suffice to decide the question.

\begin{proof}[Proof of Theorem~\ref{thm:I}]
The case $d_F=0$ was covered in Section~\ref{sec:algebra}. For a circle acting with positive-dimensional orbits, $F$ is a circle with transitive rotation action, and its real sine-cosine pairs are irreducible. Apply Theorem~\ref{thm:A}. A compact connected group of rank one is either a circle or has simple Lie algebra of type $A_1$, hence is $\mathrm{SU}(2)$ or its central quotient $\mathrm{SO}(3)$.

First take $G=\mathrm{SO}(3)$, so $H'=H$. Use the spherical harmonics and angular velocity normalization of the preceding example. On the spin $j$ shell all operators in question act on the multiplicity space $(\mathcal H_j)^H$, with the identity on the absolutely irreducible real factor $\mathcal H_j$. For brevity, one copy means one real copy of this factor. By the closed subgroup list in \cite[Section~2.1]{Ked}, a proper $H$ is trivial, an axial circle or its normalizer, cyclic, dihedral, or one of the three polyhedral groups. We consider only nonempty shells.

\paragraph{Cases admitting a simple orbit metric.}
For the axial circle and its normalizer the fixed vectors lie on the weight zero line. For trivial $H$ use Schueth's theorem \cite[Corollary~4.10]{Sch}. The case $C_2$ follows as well. A simple left-invariant metric is diagonal in some orthonormal frame of angular velocities. A half-turn about any of its axes preserves this inner product by the adjoint action and hence acts isometrically on the right. Conjugate to the prescribed axis and descend the metric. Each eigenspace downstairs lifts to an invariant subspace of an irreducible left module.

For the dihedral rotation group of order $2m$, $m\ge2$, take $C_m$ and a half-turn about a perpendicular axis. Inside the $C_m$-fixed space every positive weight plane has just one fixed line for the half-turn, which interchanges the two complex weights. The zero weight contributes at most a line. The axial metric above with $a\ne b$ separates these lines by $k^2$, also for $m=2$. This extends the squared-weight calculation of \cite[Section~3.2]{PR} for $m=3$. The transitive argument of Section~\ref{sec:algebra} gives generic simplicity on $F$, and Theorem~\ref{thm:A} applies when $q>0$.

\paragraph{The remaining multiplicities.}
For $C_m$, $m\ge3$, every invariant Laplacian acts by scalars on the weight blocks described in the bundle example, and one such Laplacian separates these blocks. There is just the zero weight below $j=m$, and the first plane occurs at $j=m$. Every reversal acts as a reflection on each positive plane.

For a polyhedral group the tangent action is irreducible, since an invariant line would put the group in an axial normalizer. Thus every orbit Laplacian is scalar on the entire shell. The normalizers of $\mathsf T,\mathsf O,\mathsf I$ are respectively $\mathsf O,\mathsf O,\mathsf I$ by \cite[Section~2.1]{Ked}. Write $m_P(j)=\dim(\mathcal H_j)^P$ for these three groups $P$. Their generating functions are given by \cite[Table~I, p.~143]{Mey}
\[
 \sum_{j\ge0}m_P(j)t^j=
 \begin{cases}
 \dfrac{1+t^6}{(1-t^3)(1-t^4)} & P=\mathsf T,\\[6pt]
 \dfrac{1+t^9}{(1-t^4)(1-t^6)} & P=\mathsf O,\\[6pt]
 \dfrac{1+t^{15}}{(1-t^6)(1-t^{10})} & P=\mathsf I.
 \end{cases}
\]
One can check the coefficients directly. For the three groups the counts of axes of orders $2,3,4,5$ are $(3,4,0,0)$, $(6,4,3,0)$ and $(15,10,0,6)$, by the vertices, edges and faces. Each axis of order $s$ contributes $s(2\lfloor j/s\rfloor+1)-(2j+1)$ to the character sum away from the identity, by summing the axial weights. Add $2j+1$ and divide by $|P|$.

The first coefficients exceeding one are at $6,12,30$. Indeed in the three denominators a second representation of a degree first occurs at the least common multiple of the exponents. The odd shifts in the last two numerators give disjoint parity, while the first numerator adds a second contribution at $6$. Under $\mathsf O/\mathsf T$ the positive part of $(\mathcal H_j)^{\mathsf T}$ has dimension $m_{\mathsf O}(j)$, and the negative part has generating function
\[
 \sum_{j\ge0}\big(m_{\mathsf T}(j)-m_{\mathsf O}(j)\big)t^j
 =\frac{t^3+t^6}{(1-t^4)(1-t^6)} .
\]
Thus below $12$ each sign occurs at most once and the first repeated sign is positive at $12$.

\paragraph{Using the frame data.}
For $q=0$ these scalar blocks give the claimed failures. For $q\ge2$ the cyclic calculation was given in the bundle example. For the polyhedral groups the algebra consists of scalars except when the tetrahedral quotient acts nontrivially, in which case its primitive ranges are the nonzero sign spaces tensored with $\mathcal H_j$. This proves the stated thresholds for $q\ge2$.

It remains to verify the same thresholds for $q=1$. In the cyclic case without a reversal all transfers and boundary data on a positive weight plane commute with its rotations. Every intersection on that block has even multiplicity, since a quarter-turn gives a complex structure on its multiplicity space. At some angle the block has a nonzero intersection by Lemma~\ref{lem:angle} applied on the block. In the polyhedral cases $W^0$ is trivial. A repeated multiplicity for identical boundary signs or identical circle character gives the same scalar problem at least twice and again fails at some angle for every transfer. This proves failure at all indicated first obstructions.

To prove success in the other shells, separate the different absolute weights in the cyclic case. Their projections belong to $\mathcal S$ of Lemma~\ref{lem:jordan} by polynomial interpolation in one orbit Laplacian. The Lie brackets there give a separate scalar $\mathrm{SL}_2(\R)$ on the value and flux for each block, since the upper and lower shears generate it. In the polyhedral cases take one block for the whole multiplicity space. We need only handle multiplicity one or a plane. On a plane we have a reflection as circle transition or at least one reflection at an interval end. Indeed a nontrivial tetrahedral datum acts by opposite signs when both characters occur. In the cyclic case every endpoint involution acting by a rotation on the plane is $I$ or $-I$ there.

Use the same scalar transfer on each block initially. Put
\[
 S=\begin{pmatrix}2&1\\1&1\end{pmatrix},\qquad
 R(\theta)S R(\theta)=\begin{pmatrix}a&b\\c&d\end{pmatrix}
 =\frac12\begin{pmatrix}u+1&2-v\\2+v&u-1\end{pmatrix},
 \qquad (u,v)=3(\cos 2\theta,\sin 2\theta).
\]
On a circle, a transition eigenline with sign $\epsilon\in\{1,-1\}$ gives $u=2\epsilon$ by the trace and determinant. Its solution space at each such angle has dimension one on the scalar data, since $a-d=1$. The two signs have disjoint angle sets.

On an interval, write $+$ for the value axis and $-$ for the flux axis. For a common eigenline the sign pairs $++,+-,-+,--$ require respectively $c,a,d,b$ to vanish. Each gives two angles modulo $\pi$. They are pairwise disjoint by $ad-bc=1$, $a-d=1$ and $b+c=2$. This treats a line and the case of a reflection with a scalar endpoint. If both ends are reflections, let their positive lines make angle $\phi$. In orthonormal coordinates along the first positive and negative lines write the initial value and flux as $(x,0)$ and $(0,y)$. The equations at the other end have matrix
\[
 \begin{pmatrix} c\cos\phi & d\sin\phi\\ -a\sin\phi & b\cos\phi \end{pmatrix},
 \qquad
 \det=bc+\sin^2\phi=1-v^2/4+\sin^2\phi .
\]
This gives four simple roots modulo $\pi$, since $4\le4+4\sin^2\phi\le8<9$. Each kernel is one-dimensional. Finally the independent scalar rotations $S\mapsto R(t)S R(t)$ shift the finite angle sets of the blocks apart. Thus one transfer has only irreducible nonzero intersections. The rank comparison~\eqref{eq:ranktest} proves success for all regular transfers.

\paragraph{Passing to the double cover.}
Let $G=\mathrm{SU}(2)$. If $-I\in H$ then it fixes the principal stratum by centrality, hence all of $M$. The action factors through $\mathrm{SO}(3)$ with the same invariant metrics, frame data and irreducibility condition. Otherwise $H$ is finite since every circle in $\mathrm{SU}(2)$ contains $-I$. Its order is odd, since $-I$ is the only element of order two. Thus $H$ projects isomorphically onto the trivial group or an odd cyclic group. Trivial $H$ is covered by \cite[Theorem~4.1]{Sch} and Theorem~\ref{thm:A}.

Write $H'=C_m$ with $m\ge3$ odd. The inverse image of $H'$ is cyclic of order $2m$ with $H$ its unique subgroup of order $m$, so the normalizer maps onto the axial normalizer and the identity component maps onto its rotations. The invariant inverse metrics are again exactly the axial ones. With the covering Lie algebra isometry the integer shells have the same operators and projected boundary data as above. This comparison is on the matrices and does not require a quotient of $M$ by a free involution.

For completeness, in spin $j$ the representation $\operatorname{Sym}^{2j}\mathbb C^2$ has weights $k=-j,-j+1,\ldots,j$ for the lifted angle, each once. The Casimir $j(j+1)$ follows from the rank-one highest weight formula with scale fixed at spin one. The central element acts by $(-1)^{2j}$. When $2j$ is odd, the antilinear map $(z_1,z_2)\mapsto(-\bar z_2,\bar z_1)$ induces on the symmetric power an equivariant antilinear map squaring to $-I$. By complex Schur's lemma all equivariant antilinear maps are scalar multiples of it, so this representation has no real form.

The generator with lifted angle $4\pi/m$ fixes exactly the weights with $m\mid 2k$. In each nonintegral spin there is no zero weight. By matrix coefficients each allowed pair $k,-k$ gives two complex copies in the complexification of the real shell, separated from other pairs by the axial metric with $a\ne b$. This pair is the complexification of one irreducible real module. Indeed a proper real summand would complexify to a single copy and supply a real form. Hence its real orthogonal projection, obtained by interpolation in the axial Laplacian, has irreducible range. Apply Lemma~\ref{lem:jordan} for positive $q$ and the single-shell test directly for $q=0$. There is no earlier half-integral obstruction.

The polyhedral orders are $12,24,60$, respectively, so every first failure in the table satisfies $j\le |H'|$. For sharpness at each order $m\ge3$, take the products $(\mathrm{SO}(3)/C_m)\times S^q$ for fixed $q\ge1$ with the action on the first factor only. Every orbit is principal, there is no reversal and the first failure is at $m$. The same conclusion holds for $q=0$ using the orbit alone. This proves the assertion about uniform bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:J}]
Pull back to the covering product. Taking full inverse images of stabilizers identifies the frame bundles and normalizer quotients and leaves both the metrics and irreducibility unchanged. Divide out the central subgroup $H\cap A$, which fixes the dense principal stratum. Only frequencies trivial on $H\cap A$ occur. We continue to write $A$ for the quotient torus and $H$ for the image of the stabilizer. Let $P_{\mathrm{rot}}$ be the projection of $H$ to $\mathrm{SU}(2)$. The stabilizer is now the graph
\[
 H=\{(s,\phi(s)):s\in P_{\mathrm{rot}}\}
\]
of a continuous homomorphism $\phi:P_{\mathrm{rot}}\to A$, since projection onto the first factor is injective on the compact group $H$. A normalizer representative $(w,t)$ satisfies
\[
 w P_{\mathrm{rot}} w^{-1}=P_{\mathrm{rot}},\qquad \phi(wsw^{-1})=\phi(s)\quad(s\in P_{\mathrm{rot}}).
\]
All central translations belong to $W^0$.

Let $\rho_j$ denote the action on $U_j=\operatorname{Sym}^{2j}\mathbb C^2$. We use the Peter--Weyl convention $U^*\otimes U^H$ for $U=U_j\otimes\nu$ on the covering product \cite[Theorem~1.1]{PR}. Its coefficients have the form
\[
 f(s,a)=\ell(\rho_j(s)v)\nu(a),\qquad \ell\in U_j^*,\quad v\in U_j.
\]
The left action on functions has central character $-\nu$, while right translation by a normalizer representative $(w,b)$ acts on $v$ by $\nu(b)\rho_j(w)$. In particular, right $H$-invariance selects the multiplicity space
\[
 \{v\in U_j:
      \rho_j(s)v=\nu(\phi(s))^{-1}v\text{ for all }s\in P_{\mathrm{rot}}\}.
\]
Choose the normal metric on the product with the rank-one normalization of Section~\ref{sec:intro} and dual torus form $Q$ so that $j(j+1)+Q(\nu)$ separates $(j,\{\nu,-\nu\})$. This is possible because $\nu\nu^{\mathsf t}$ determines $\nu$ up to sign, so each unwanted equality excludes at most a proper affine hyperplane in the open cone of positive quadratic forms $Q$ on real frequency space. There are only countably many equalities. Complex conjugation exchanges the frequencies $\nu$ and $-\nu$. At $\nu\ne0$ a complex multiplicity line and its conjugate give one real irreducible, since the central characters are distinct. For a torus alone this argument suffices on every shell, including the single constant at frequency zero. Use Theorem~\ref{thm:A} for positive orbit dimension and codimension, and Section~\ref{sec:algebra} for the other cases.

If $P_{\mathrm{rot}}$ is infinite, it contains a circle, so the multiplicity is at most one by the weight string. At zero frequency the circle contains $-I$ and only integral spins occur. The same simplicity conclusion follows. Assume now $P_{\mathrm{rot}}$ finite and denote its image in $\mathrm{SO}(3)$ by $H'$. The orbit is covered by the group and inverse metrics are exactly the positive tensors invariant under $\operatorname{Ad}(P_{\mathrm{rot}})\oplus1$. At zero frequency all torus derivatives vanish, and every invariant inverse metric on $\mathrm{SU}(2)/P_{\mathrm{rot}}$ occurs in this way. The argument for Theorem~\ref{thm:I} therefore applies with the actual projected frame elements. For cyclic projections all axial rotations centralize $P_{\mathrm{rot}}$ and remain available. For dihedral and polyhedral projections the connected frame motions project trivially. Thus the table gives exactly the first failures at frequency zero.

Consider a nonzero frequency. If $H'$ is trivial or cyclic, choose a unit angular velocity $X$ centralizing $P_{\mathrm{rot}}$ and $Y\in\operatorname{Lie}(A)$ with $d\nu(Y)=i\eta\ne0$. Adding a small nonzero multiple $c$ of $X\otimes Y+Y\otimes X$ to the normal inverse form shifts the eigenvalue on angular weight $k$ by $-2c(ik)(i\eta)=2ck\eta$. Indeed the two commuting derivatives act on the right factor by $ik$ and $i\eta$. This separates the signed weights. For a dihedral projection, including order four, the axial square separates absolute weights. A lifted perpendicular half-turn exchanges the lines of weights $k,-k$ for $k>0$, leaving at most one line for the prescribed character on their sum. Thus in these cases each shell passes by Lemma~\ref{lem:jordan} or directly for $q=0$.

For the three polyhedral projections, lifts of two perpendicular half-turns have commutator $-I$, as seen from perpendicular imaginary unit quaternions. Such half-turns occur in each group, for example by taking the standard inscribed tetrahedral subgroup. Hence the character factors through $H'$ and only integral spins occur. We check that no character lowers the first failure.
\begin{itemize}
\item For $\mathsf I\simeq A_5$ there is no nontrivial linear character. For $\mathsf O\simeq S_4$ the sign is the only additional character, with multiplicity $m_{\mathsf T}(j)-m_{\mathsf O}(j)$, first exceeding one at $15$ by the sign series in the proof of Theorem~\ref{thm:I}.
\item For $\mathsf T\simeq A_4$ any nontrivial character and its conjugate have equal multiplicity by reality. Both lie in the space fixed by the Klein four subgroup, of dimension $(2j+1+3(-1)^j)/4$ by the half-turn traces. This is at most three for $j<6$, so each multiplicity is at most one.
\item If a tetrahedral frame element projects nontrivially to $\mathsf O/\mathsf T$, it acts by inversion on the abelianization $C_3$ of $\mathsf T$, as is seen by conjugating a three-cycle by a transposition. The graph identity forces $\phi$ to be trivial, since it factors through $C_3$ and is unchanged by inversion. Thus below $12$ the only possible repetition consists of two different octahedral signs.
\end{itemize}
When the tetrahedral frame data are nontrivial, $H=P_{\mathrm{rot}}\times\{1\}$ and $W=(\mathsf O/\mathsf T)\times A$. For $q\ge2$ multiply by an inverse central translation in $\Gamma$ to recover the pure sign operator. Its projections separate the two lines. On a circle with transition $(w,a)$ use the transfer
\[
 T=\operatorname{diag}(R_{(1,a)},R_{(1,a)})S,
\]
where $S$ is the scalar transfer of the proof of Theorem~\ref{thm:I}, acting on value and flux. The diagonal factor lies in $\mathcal L$ and commutes with the rotations, so cancellation in the matching equation leaves just the two signs of $w$. On an interval each endpoint involution has $a^2=1$. A central phase of $-1$ interchanges the two boundary signs there, preserving distinctness of the two ordered sign pairs. Thus $S$ gives disjoint angle sets for the two lines, with one complex copy per angle and its conjugate at the opposite frequency. Apply~\eqref{eq:ranktest}. This case of nontrivial frame data cannot occur at $q=0$.
\end{proof}

The minimum over frequencies matters. For the transitive quotient by the graph of the octahedral sign in $\mathrm{SU}(2)\times S^1$ (pull the sign back to the binary octahedral group), spin $15$ has multiplicity two at frequency one and one at zero by the series in the proof of Theorem~\ref{thm:I}. There are no mixed inverse tensors since the octahedral tangent action has no fixed vector. Hence at spin $15$ the frequency-one test fails and the frequency-zero test passes, although the first failure at spin $12$ is already present at zero.

\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\clearpage
\begingroup\small\raggedright

\endgroup

\medskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par

\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{4pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\bibitem{AB} M. M. Alexandrino and R. G. Bettiol, \doilink{10.1007/978-3-319-16613-1_3}{Proper and isometric actions}, in \emph{Lie Groups and Geometric Aspects of Isometric Actions}, Springer, 2015, 51--84.
\bibitem{Ar} N. Aronszajn, \href{https://sites.math.washington.edu/~blwilson/Nodal/Aronszajn.pdf}{A unique continuation theorem for solutions of elliptic partial differential equations or inequalities of second order}, \emph{J. Math. Pures Appl.} (9) \textbf{36} (1957), 235--249.
\bibitem{BM} G. C. Brito and M. A. M. Marrocos, On the generic simplicity of the spectrum for connection Laplacian and $G$-simplicity on principal bundles, \arx{2602.12884v1} (2026).
\bibitem{Can} Y. Canzani, \href{https://canzani.web.unc.edu/wp-content/uploads/sites/12623/2016/08/Laplacian.pdf}{Analysis on Manifolds via the Laplacian}, Math 253 lecture notes, Harvard University, 2013.
\bibitem{CJLS} D. Cianci, C. Judge, S. Lin and C. Sutton, \doilink{10.1093/imrn/rnad102}{Spectral multiplicity and nodal domains of torus-invariant metrics}, \emph{Int. Math. Res. Not. IMRN} \textbf{2024} (2024), no. 3, 2192--2218.
\bibitem{GZ} K. Grove and W. Ziller, \doilink{10.2307/2661385}{Curvature and symmetry of Milnor spheres}, \emph{Ann. of Math.} (2) \textbf{152} (2000), 331--367. See also \arx{math/0007198v1}.
\bibitem{Ked} M. K\k{e}dziorek, \doilink{10.2140/agt.2017.17.3095}{An algebraic model for rational $\mathrm{SO}(3)$-spectra}, \emph{Algebr. Geom. Topol.} \textbf{17} (2017), 3095--3136. Numbering from \arx{1611.08415v1}.
\bibitem{KM} A. Kriegl and P. W. Michor, Differentiable perturbation of unbounded operators, \arx{math/0204060v4} (2003).
\bibitem{LR} E. A. Lauret and F. Rossi Bertone, Strongly isotropy irreducible spaces whose Laplacians have all their eigenspaces irreducible, \arx{2610.15113v1} (2026).
\bibitem{MG} M. A. M. Marrocos and J. N. V. Gomes, \doilink{10.1007/s12220-018-00106-x}{Generic spectrum of warped products and $G$-manifolds}, \emph{J. Geom. Anal.} \textbf{29} (2019), 3124--3134. Numbering from \arx{1804.02726v2}.
\bibitem{Mey} B. Meyer, \doilink{10.4153/CJM-1954-016-2}{On the symmetries of spherical harmonics}, \emph{Canad. J. Math.} \textbf{6} (1954), 135--157.
\bibitem{MS} E. Morozov and E. Shelukhin, Generic equivariant simplicity of the spectrum of Laplace-type operators with finite symmetry, \arx{2611.15832v1} (2026).
\bibitem{PR} D. Petrecca and M. R\"oser, \doilink{10.1007/s00209-018-2088-z}{Irreducibility of the Laplacian eigenspaces of some homogeneous spaces}, \emph{Math. Z.} \textbf{291} (2019), 395--419. Numbering from \arx{1707.01403v2}.
\bibitem{Sch} D. Schueth, \doilink{10.1007/s10455-017-9553-5}{Generic irreducibilty of Laplace eigenspaces on certain compact Lie groups}, \emph{Ann. Global Anal. Geom.} \textbf{52} (2017), 187--200. Numbering from \arx{1602.04602v1}.
\bibitem{Y} S.-T. Yau, \doilink{10.1090/pspum/054.1/1216573}{Open problems in geometry}, in \emph{Differential Geometry: Partial Differential Equations on Manifolds}, Proc. Sympos. Pure Math. \textbf{54}, Part 1, Amer. Math. Soc., 1993, 1--28.
\bibitem{Z} S. Zelditch, \doilink{10.5802/aif.1219}{On the generic spectrum of a Riemannian cover}, \emph{Ann. Inst. Fourier (Grenoble)} \textbf{40} (1990), 407--442.
\end{thebibliography}
\end{document}